\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,booktabs,longtable,array}
\usepackage[margin=28mm,headheight=15pt,footskip=12mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz,float}
\definecolor{ink}{RGB}{22,56,91}
\definecolor{refblue}{RGB}{27,78,108}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=refblue,urlcolor=refblue,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\setlist{topsep=5pt,itemsep=2pt}
\usepackage{mathrsfs}

\hypersetup{pdftitle={Unipotent Coefficients and Cyclotomic Hecke Actions on Periodic Deligne-Lusztig Varieties},pdfauthor={Yifeng Zhang},bookmarksdepth=2}
\title{\bfseries Unipotent Coefficients and Cyclotomic Hecke Actions on Periodic Deligne--Lusztig Varieties}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Parabolic Deligne--Lusztig varieties realize induction from a rational Levi subgroup in the cohomology of a finite cover.
Periodicity of the relative position gives braid operators, which can permute the irreducible coefficients on that cover.
For a non-extendable periodic ribbon and any irreducible unipotent coefficient we prove disjointness across cohomological degrees and identify the image of the normalized geometric action of the stabilizer braid group with the full commutant, a specialized cyclotomic Hecke algebra.
We determine the weights and the endomorphism algebra of the unipotent part of the cover and deduce disjointness for constant coefficients on every periodic parabolic variety.
\end{abstract}

\section{Introduction}

The construction of Deligne and Lusztig \cite{DL} expresses
induction from rational maximal tori by the alternating sums of
cohomology groups. The individual groups depend on the geometry
of the chosen relative position. Brou\'e and Michel \cite{BM97}
related periodic positions to the braid groups of reflection
centralizers. This connects Springer's theory of regular elements
\cite{SpringerReg}, the subquotients of Lehrer and Springer \cite{LS}
and the generic character theory of Brou\'e, Malle and Michel
\cite{BMM}. The inner product of induced characters, however,
cannot detect cancellation between cohomological degrees.

Digne, Michel and Rouquier \cite{DMR} studied endomorphisms
obtained by moving initial segments of galleries. Digne and
Michel \cite{DM2006,DM} developed this construction for roots
of the full twist and for parabolic varieties. The conjectures
of \cite[\S9]{DM} distinguish the group of braid symmetries,
the image of its action and the degrees of the individual
constituents. The full-twist theorem of Bonnaf\'e, Dudas and
Rouquier \cite{BDR} and the induction of Dudas \cite{DudasA}
give explicit answers for elementary induction in split type
$A$. The formulas proposed by Craven \cite{CravenI,CravenII}
concern the finer problem of predicting cohomological
degrees from generic degrees.

Cyclotomic Hecke algebras were introduced in this context by
Brou\'e and Malle \cite{BroueMalle}. The virtual characters and
relative reflection groups in the theory of cyclotomic
Harish--Chandra series are described in
\cite[Theorem~3.2]{BMM} and \cite[Theorem~5.7]{BroueBoston}.
See also \cite[\S3]{TX} for the parameter conjecture and
\cite{MalleExt} for extensions of unipotent characters to
inertia groups. On the cohomological side, the arguments in
\cite{ZDisjoint,ZConcentration} treat elliptic classes and
filtrations for induction. The calculations in
\cite{ZDegrees,ZRepeated} illustrate the difference between
cohomological degree and Frobenius weight.

Eteve \cite{EteveGeneric} constructs a category interpolating
unipotent representations at different field sizes. His results
on periodic elements \cite[Theorems~1.0.7--1.0.9 and
3.5.2]{Ete} include concentration of covering endomorphisms
for chosen representatives at small angles and surjectivity of
the braid action for good roots of the full twist when the diagram
action is trivial. Concentration on a cover already implies
disjointness for each direct summand over a field of
characteristic zero. The passage to arbitrary representatives
in \cite[Remark~3.5.3]{Ete} has an additional hypothesis.
Baoyu Zhang \cite[Theorem~85.1 and \S\S27, 86--89]{BZ}
proposes a proof of the constant-coefficient parabolic
conjectures, including a trace assertion. We use the geometry
of transverse rotations and the method of trace congruences
from that work. We explain after
Corollary~\ref{cor:coeff-upper} how the filtration in
\cite[Corollary~27.2(ii)]{BZ} also implies disjointness for
unipotent coefficients.

The issue addressed here is to identify the geometric action
on each multiplicity space. An extension of the coefficient
enters the trace of a lifted path. A smaller local reflection
order changes the power of a meridian that acts on the
coefficient. We keep track of both changes and use the
freeness theorem \cite{Etingof} and the
Knizhnik--Zamolodchikov functor \cite{GGOR,GGORcorr} in
passing to the original field. We obtain the existence of
parameters for the specified geometric image. The argument
does not identify a canonical symmetrizing trace, the full
parameter list proposed in \cite[(3.2), Conjecture~3.3]{TX}
or an abstract braid centralizer.

Let $G$ be a connected
reductive group over $\overline{\mathbb F}_p$ and $F$ an isogeny such
that $F^\delta$ is a split Frobenius of cardinality $q^\delta$,
where $q>1$. Write $\Gamma=G^F$, $K=\overline{\mathbb Q}_\ell$
for $\ell\ne p$, $(W,S)$ for the Weyl system of a stable Borel
pair, and $\phi$ for the diagram action of $F$. For $I\subseteq S$
let $W_I$ be the standard parabolic subgroup, $w_I$ its longest
element and $\underline w$ the positive braid lift of $w$.
Write $w_0=w_S$ and
$\Pi_I=\underline{w_0}^{\,2}\underline{w_I}^{\,-2}$.
A positive ribbon is a product of positive lifts carrying the
simple system of a terminal parabolic to that of the initial
parabolic, with the shortest double-coset representative used at
each step. Consider a ribbon $\mathbf b$ from $I$ to $\phi I$
satisfying
\[
    (\mathbf b\phi)^d=\Pi_I^k\phi^d,\qquad
     \phi^d I=I,\qquad d,k\ge 1 .
\]
Fix the pair $(d,k)$ in this equation. A proper extension
replaces $I$ by $J\subsetneq I$ and $\mathbf b$ by
$\mathbf v\mathbf b$ with $\mathbf v$ positive in the braid monoid
of $W_I$, subject to the same equation and $\phi^dJ=J$ with
$J$ in place of $I$.
We also allow the identity extension $J=I$, $\mathbf v=1$.
A ribbon is non-extendable if there is no proper extension.
Let $b$ be the Weyl image of $\mathbf b$ and $\dot b$ its
product Tits lift. For the standard Levi $L_I$, set
$F_I=\operatorname{Ad}(\dot b)F|_{L_I}$, $M=L_I^{F_I}$
and $\zeta=\exp(2\pi i k/d)$. A character is called
unipotent if it occurs in some toral Deligne--Lusztig character
with trivial torus coefficient. Write $Y$ for the parabolic cover
and $X=X_G(I,\mathbf b\phi)=Y/M$ for its quotient, as defined in
Section~\ref{sec:prelim}. For an irreducible unipotent character
$\theta$ of $M$, set
\[
 \mathcal V_\theta^j=\operatorname{Hom}_{M}
              (V_\theta,H_c^j(Y,K)),\qquad
 \mathcal V_\theta=\bigoplus_j\mathcal V_\theta^j ,
\]
where $V_\theta$ affords $\theta$ and $M$ acts by pullback along
right translation. For a non-extendable ribbon let
$V=\ker(b\phi-\zeta)$ on the complex reflection space.
The normalizer of $V$ modulo $W_I$ acts on the coefficients by
the representatives preserving the positive system of $I$.
Denote the stabilizer of $\theta$ by $C_\theta$.

Set $C=N_W(V)/W_I$. Here and below a reflection is a
nonidentity finite-order linear map fixing a hyperplane pointwise.
For a finite complex reflection group $D$ on a space $U$,
let $U^{\rm reg}$ be the complement of the reflecting
hyperplanes and write $B(D)=\pi_1(U^{\rm reg}/D)$. Its
positive meridians are the paths to small positively oriented
loops about the smooth parts of the reflecting divisors,
followed by the reverse paths. A cyclotomic Hecke algebra here
is a quotient of the braid group algebra in which each such
meridian satisfies a monic relation with roots given by roots
of unity times integral powers of one parameter, one root
for each element of the cyclic pointwise stabilizer. We use
the precise presentation \eqref{eq:descent-H} and specify
the group-algebra specialization. Write $\xi^\vee$ for the
character of the dual of $V_\xi$ and $\operatorname{Irr}(M)$
for the irreducible characters over $K$. The duality convention
in the next statement comes from pullback for a right action.

The following comparison concerns non-extendable ribbons.
For $\theta=1$ averaging identifies $\mathcal V_1$ with
$H_c^*(X,K)$. In general the space on which we compute the
commutant is $\mathcal V_\theta$, with the choice of extension
and the normalization specified below.
\begin{center}
\small
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\begin{tabular}{@{}L{.248\linewidth}L{.241\linewidth}L{.432\linewidth}@{}}
\toprule
Statement & Braid group and space & Scope of the assertion\\
\midrule
\cite[Conjectures~9.1]{DM}
 & Commuting ribbons on $H_c^*(X,K)$
 & An abstract braid group identification, special Hecke
 action, parity disjointness and surjectivity.\\[3pt]
\cite[Theorem~85.1]{BZ}
 & $B(C)$ on $H_c^*(X,K)$
 & Parts (i) and (ii) give a braid group identification, disjoint degrees,
 the commutant and its canonical trace.\\[3pt]
Theorem~\ref{thm:coeff-DC} below
 & $B(C_\theta)$ on $\mathcal V_\theta$
 & With a chosen extension the normalized geometric action
 gives the full commutant.\\
\bottomrule
\end{tabular}
\end{center}

For a unipotent label $\xi$ set $c_\xi=2N_\xi-a_\xi-A_\xi$,
where $N_\xi$ is the number of positive roots in its group
and $a_\xi,A_\xi$ are the least and greatest exponents of
its generic degree. We use the convention on orbits of
simple factors in Section~\ref{sec:coeff-rotation}.

\begin{theorem}\label{thm:main}
\leavevmode\begin{enumerate}[label=\textup{(\roman*)}]
\item
For non-extendable $\mathbf b\phi$ the modules
$\mathcal V_\theta^i$ and $\mathcal V_\theta^j$ have no common
simple constituent when $i\ne j$. The group $C_\theta$ is a
complex reflection group. The character $\theta$ extends to
$M\rtimes C_\theta$. After choosing such an extension and
normalizing by a linear character of $B(C_\theta)$, the
geometric action induces an isomorphism
\[
       K\otimes_{\overline{\mathbb Q}}\mathcal H_{q^{1/a}}(C_\theta)
                 \ \xrightarrow{\ \sim\ }\
                 \operatorname{End}_{K\Gamma}(\mathcal V_\theta)
\]
for a positive integer $a$ and a cyclotomic Hecke algebra
of dimension $|C_\theta|$. At a chosen $a$th root of $\zeta$
the algebra specializes to the group algebra of $C_\theta$.
Its commutant on $\mathcal V_\theta$ at $q^{1/a}$ is the image
of $K\Gamma$.

\item
Still in the non-extendable case, distinct $C$-orbits of
irreducible unipotent coefficients give disjoint
$\Gamma$-supports. On the sum of the unipotent $M$-isotypic
components of $H_c^*(Y,K)$ the commutant of $\Gamma$ is generated
by $M$ and the geometric action of $B(C)$. The degrees of this
sum are pairwise disjoint as $\Gamma$-modules.
For each constituent $\rho$ of $\mathcal V_\theta$, a
sufficiently divisible power $(F^n)^*$ acts on its
multiplicity space by the scalar $q^{nk(c_\rho-c_\theta)/d}$.
The weight is therefore $(2k/d)(c_\rho-c_\theta)$.

\item
For every periodic ribbon, including every extendable one,
$H_c^*(X,K)$ has disjoint constituents in different degrees.
For an extension $\mathbf v\mathbf b\phi$ at $J\subseteq I$,
let $Z$ be the parabolic variety of the inner word $\mathbf v$
in $L_I$ with endomorphism $F_I$. Then
\[
 H_c^*(X_G(J,\mathbf v\mathbf b\phi),K)
 \simeq
 \bigoplus_{\mu\in\operatorname{Irr}(M)}
 \mathcal V_{\mu^\vee}\otimes_K
 \operatorname{Hom}_M(V_\mu,H_c^*(Z,K))
\]
with total grading, using the same definition of
$\mathcal V$ for every irreducible coefficient.
\end{enumerate}
\end{theorem}

Section~\ref{sec:prelim} fixes the geometric and algebraic
conventions. We then construct a path of cyclic moves to a
chamber admitting a rotation, define the braid operators and
determine the stabilizer. Equal subdivisions reduce the
cohomological calculation to one relative position in a product
group. The filtration of Section~\ref{sec:flag-filtration} yields
a dimension bound. The trace comparison and the rank-one
calculation identify the relations, and
Section~\ref{sec:descent} proves the double centralizer assertion.
Section~\ref{sec:extensions} deduces the result for constants
by using an inner ribbon of minimal parabolic type.

\section*{Use of AI}

During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\section{Preliminary}\label{sec:prelim}

\subsection{Ribbons and covering varieties}

Fix a stable Borel pair $B\supset T$ and write $P_I=L_I U_I$
for the associated parabolic with unipotent radical $U_I$.
We recall the conventions of \cite[\S\S5--8]{DM}. The positive
braid monoid is generated by $S$ subject to the Coxeter braid
relations, without the order-two relations. Its length function
is denoted by $\ell$, as is the Coxeter length on $W$.
A simple ribbon $\underline u:I\to J$ has $u$ shortest in
$W_I u W_J$ and carries the simple roots of $J$ to those of
$I$. A positive ribbon has a factorization into these arrows.
Intertwining simple roots gives the braid relations
$\underline u\,s=s'\underline u$ for corresponding generators.
The periodic equation in the introduction automatically gives
the ribbon conditions by \cite[Theorem~8.3]{DM}.

Use the $F$-equivariant Tits lifts of \cite[Proposition~7.14]{DM}
and their multiplicative extension to braids. Write a ribbon as
$\mathbf b=\underline u_1\cdots\underline u_l$ with successive
types $I_0=I,\ldots,I_l=\phi I$. Allow a step equal to one.
The cover $Y=\widetilde X_G(I,\mathbf b\phi)$ is the variety of
lists of cosets $g_jU_{I_j}$ with $g_lU_{I_l}=F(g_0)U_{\phi I}$
and
\[
         g_{j-1}^{-1}g_j\in U_{I_{j-1}}\dot u_j U_{I_j}.
\]
Left multiplication by $\Gamma$ commutes with the right action
of $M$ by $g_j\mapsto g_j m_j$, where $m_0=m$ and
$m_j=\dot u_j^{-1}m_{j-1}\dot u_j$. The quotient $X$ is the
variety of the corresponding parabolic flags in relative positions
$u_j$ and $Y\to X$ is a finite torsor. Inserting intermediate
flags in a length-additive product gives canonical identifications
\cite[Theorem~6.2, Lemmas~7.11 and~7.18]{DM}. For $I=\varnothing$
the quotient is a complete-flag gallery. For the trivial coefficient
$\mathcal V_1=H_c^*(X,K)$ by averaging.

\subsection{Characters, degrees and braid groups}

We use the standard action of a left group on cohomology by
inverse pullback. For a right translation $y\mapsto ym$, direct
pullback is a left action $S_m$ and inverse pullback is a right
action. Thus
\[
       \mathcal V_\theta\simeq H_c^*(Y,K)\otimes_{KM}V_\theta^\vee .
\]
All finite group algebras on cohomology are semisimple. The
connected reductive groups themselves act on varieties and on
equivariant sheaves. When we use a Hom in their equivariant
derived category we explicitly indicate the algebraic group.

We recall two character facts. For $w\in W$ write $R_w$ for
the alternating $\Gamma$-character on the compact cohomology
of $X_G(\varnothing,\underline w\phi)$, the Deligne--Lusztig
character of the torus of type $w$ with trivial coefficient.
The characters $R_w$
satisfy the toral orthogonality formula \cite{DL}. In particular
$\langle R_w,R_w\rangle\le |W|$. The projection onto their span
preserves the degree of a unipotent character, since the
unipotent part of the regular character belongs to the span
\cite[(1.31)]{BMM}, \cite[\S3.3.23]{DMR}. In other words, if $\chi$ is a unipotent
irreducible of $\Gamma$, then $\chi(1)$ is the value at one
of its orthogonal projection onto the toral span.
For induction with any
finite-dimensional $KM$-module $D$,
\begin{equation}\label{eq:degree-ind}
 \sum_i(-1)^i\dim(H_c^i(Y)\otimes_{KM}D)
       =\epsilon\,\frac{|\Gamma|_{p'}}{|M|_{p'}}\dim D,\qquad
 \epsilon\in\{1,-1\}.
\end{equation}
Here $|H|_{p'}$ is the largest divisor of $|H|$ prime to $p$.
Indeed the tuple $(\dot u_1,\ldots,\dot u_l)$ defines one
Lusztig induction in the product of $l$ copies with endomorphism
$(z_1,\ldots,z_l)\mapsto(z_2,\ldots,z_l,F(z_1))$.
Conjugate its Levi to a rational one by solving the Lang equation
for the tuple. Projection to the first entry identifies the two
finite groups with $\Gamma$ and $M$ and the cover with the displayed
list of cosets. The ordinary degree formula
\cite[Proposition~10.2.9]{DMbook} gives \eqref{eq:degree-ind},
as also in \cite[Proposition~87.1]{BZ}.

\begin{example}
For split $G=\mathrm{GL}_2$, $I=\varnothing$ and the sole simple
reflection $s$, the equation has $(d,k)=(2,1)$. The quotient is
$\mathbb P^1\setminus\mathbb P^1(\mathbb F_q)$. Its compact
cohomology is the augmentation summand $\mathrm{St}$ of the
permutation representation in degree one and $K(-1)$ in
degree two, by localization on the projective line. The
meridian acts by $1$ and $q$ respectively. This gives the
two-dimensional algebra $K[Z]/((Z-1)(Z-q))$, with group-algebra
specialization at $q=-1$.

In the same group take $I=S$ and $\mathbf b=1$. The equation
of periodicity holds for every pair $(d,k)$ because $\Pi_S=1$.
For $(2,1)$ the ribbon extends to $J=\varnothing$ by
$\mathbf v=\underline s$. For $(3,1)$ such an extension would
require $3\ell(\mathbf v)=2$, which is impossible. This explains
why the pair is fixed in the definition of extendability.
\end{example}

\subsection{Geometric and representation-theoretic inputs}

We collect the facts used in the proofs, together with our
normalizations. All operations on sheaves are derived unless
the sheaf itself is specified. For a complex $A$ our convention
is $H^i(A[r])=H^{i+r}(A)$. A filtration of a complex means
successive distinguished triangles. Write $\mathcal B=G/B$
for the variety of Borel subgroups. The diagonal $G$-orbits
in $\mathcal B^2$ are indexed by relative position in $W$.
Bruhat order is the closure order on these orbits. Equivalently
$x\le y$ if a reduced expression for $y$ contains a reduced
expression for $x$ as a subword. A gallery of relative
positions is a sequence of flags with the prescribed positions
between successive terms and with last flag the image of the
first under $F$. Replacing an orbit by its closure gives a
closed position. Open and closed positions can be concatenated
in the completed monoid of \cite[\S2.1.2]{DMR}.

We use three properties of the parabolic construction.
First, a prefix of a ribbon can be moved past the remaining
factors by applying $F$ to that prefix. This induces a map of
covering varieties, compatible with the change of Levi by
the product lift of the prefix. On cohomology the map is
invertible \cite[Definition~7.21 and Lemma~7.22]{DM}.
Second, inserting a ribbon inside a Levi gives a contracted
product of the outer cover and the inner variety
\cite[Propositions~7.19 and~7.24]{DM}. Here $Y\times_M Z$
means the quotient of $Y\times Z$ by
$(y,z)\mapsto(ym^{-1},mz)$. Its compact cohomology is the
invariant part of the tensor product, by finite descent and
averaging. Third, for a non-extendable element, $V$ is a
maximal $\zeta$-eigenspace in $W\phi$, with pointwise
stabilizer precisely $W_I$. Equivalently no element of
$W_I b\phi$ has a $\zeta$-eigenvector on the root span of $I$
\cite[Theorem~8.3 and Lemma~8.6]{DM}. Maximal eigenspaces
are conjugate. On $V$ the reflecting hyperplanes of the
normalizer quotient are the proper restrictions of the
ambient reflecting hyperplanes \cite{SpringerReg,LS}.

Fix a split power of Frobenius defined over $\mathbb F_Q$,
enlarging the field so that the correspondences in use are
defined there. A generalized eigenvalue of weight $j$ has
absolute value $Q^{j/2}$ under every complex embedding.
The Tate twist $(1)$ divides eigenvalues by $Q$.
Purity of a complex of weight $M$ means the upper weight
bound $M$ and the dual upper bound $-M$ for its Verdier
dual. On a point this says that cohomology in degree $i$
has weight $M+i$. Proper direct image preserves purity.
Smooth pullback preserves it and smooth surjective pullback
detects it \cite{WeilII,BBDperverse}. A smooth projective
variety has pure cohomology of weight $i$ in degree $i$.
When an alternating restriction complex has such groups
in each row indexed by $i$, the first differential stays
in the row and the later ones vanish by the weight difference.

Convolution on equivariant kernels on $\mathcal B^2$ integrates
over the middle flag of a triple. Its unit without an extra
shift is the constant sheaf of the diagonal. With a shift
$[-N]$ on convolution the unit is shifted by $[N]$. We use
the first convention in the flag filtration and the second
for perverse sheaves. Pullback to the graph of $F$ followed
by global sections is the complete-flag induction functor.
Its image generates exactly the unipotent part of the derived
category of $K\Gamma$-modules \cite[\S2.1]{BDR}.
In particular every individual cohomology group of an open
complete-flag gallery is unipotent
\cite[Proposition~3.3.10(i)]{DMR}. The alternating class of
such a gallery is $R_w$ for its Weyl image $w$, even for
a nonreduced word \cite[Corollary~7.32]{DM}.

We use the ordinary Hecke algebra of $(W,S)$ with braid
generators $T_s$ and $(T_s+1)(T_s-x)=0$. For positive real
$x$ its simples are labelled by the irreducibles of $W$
by deformation from $x=1$. In split principal series the
corresponding $\Gamma$-modules occur in functions on the
rational flags with multiplicity the dimension of the Weyl
label. On partial flags of type $I$ the multiplicity is
the dimension of the $W_I$-fixed space
\cite{DMbook,GeckMalle}. In type $A$ we use partitions
with the row partition giving the trivial representation.
Young's rule tests invariants of a Young subgroup by dominance
of partitions \cite{MathasHecke}. A partition dominates another
if the sum of its first $j$ parts is at least the corresponding
sum for every $j$.

\subsection{Induction, weights and traces}

We fix an embedding of $\overline{\mathbb Q}$ into $K$ and
use a complex realization to discuss roots of unity and absolute
values. Rational powers of positive real numbers are taken
positive in that realization. All tensor products over finite
group algebras use inverse pullback for the right action on
cohomology. Derived tensor products over these algebras have
no higher Tor on modules. The alternating trace of an
endomorphism on a bounded complex of finite-dimensional
spaces is the sum of its traces on cohomology with signs
$(-1)^i$.

We use the following forms of the trace and induction theorems.
The Grothendieck--Lefschetz formula \cite{DL,Varshavsky}
equates the alternating trace of Frobenius on compact
cohomology with the number of fixed points.
For a correspondence over a finite field satisfying the
quasi-finiteness and boundary hypotheses of
\cite[Theorem~2.3.2]{Varshavsky}, its trace after a sufficiently
large Frobenius power is a sum of local traces at the fixed points.
For the rotation correspondences the fixed point expression
of \cite[Lemma~88.2 and Proposition~88.3]{BZ} is recalled in
Section~\ref{sec:coeff-trace}. We keep the finite Levi action
in that expression until we take the character projector.

For an open complete-flag word its alternating trace, with
a sufficiently divisible split power, is the Hecke trace
paired with the almost characters
\cite[Corollary~7.31]{DM}, \cite[\S3.3]{DMR}. In particular
the full twist has scalar $x^{2N-a-A}$ on a Hecke simple
at parameter $x$, with $a,A$ the lowest and highest powers
in its generic degree, $N$ the number of positive roots.
The scalar agrees for Weyl labels and unipotent labels paired
nontrivially by the almost characters
\cite[Lemma~9.3 and Proposition~9.4]{DM}. We give the
contragredient convention in Section~\ref{sec:coeff-rotation}.

For ordinary Frobenius put $e=\operatorname{ord}(\zeta)
=d/\gcd(d,k)$. In the setting of the cyclotomic
Harish--Chandra theorem \cite[Theorem~3.2]{BMM}, an
$e$-split Levi is the centralizer of a torus of cyclotomic
type $\Phi_e$. Here the order polynomial of the torus is
a power of the $e$th cyclotomic polynomial. An $e$-cuspidal
unipotent character has zero Lusztig restriction to all
proper $e$-split Levi subgroups. For such pairs the theorem
gives the partition into series and the signed virtual
multiplicities indexed by relative Weyl group characters.
In particular, once the pair and virtual induction in question
are identified, the norm squared is the order of the relative
group. Under disjointness that norm squared equals the
dimension of the commutant, since the signs then disappear
on squaring the multiplicities. To prove that particular
operators span the commutant we will use a trace pairing.

\subsection{Labels for the odd orthogonal examples}
In split type $B$ we use the symbol convention of
\cite[\S4.4]{GeckMalle} and \cite[\S\S2.5, 4.4]{ZDegrees}.
A symbol consists of two unordered rows of distinct
nonnegative integers, up to a simultaneous shift that adds
one to every entry and adjoins zero to both rows. With $l$
entries in total its rank is their sum minus $(l-1)^2/4$.
The absolute difference of the row lengths is odd. A row
$\{a_1<\cdots<a_m\}$ encodes the partition with parts
$a_j-j+1$ in reverse order, omitting zeros. The row is
called a beta-set for that partition. Reading the longer
row first gives a bipartition. Difference one gives the
principal series and difference three the series of the
cuspidal unipotent character of rank two. Its cuspidal symbol
is $(\{0,1,2\},\varnothing)$. In these series ordinary
Harish--Chandra induction along a split line adds one box
to either partition, with multiplicity one. Equivalently,
one raises an entry by one within its row, avoiding occupied
positions and shifting first if necessary.

We also use the following case of the signed one-cycle
formula \cite[\S2.6, Theorem~4.1 and (4.1)]{ZDegrees}.
In coordinates numbered from the short end let $s_0$ change
the first sign and $s_i$ exchange $i,i+1$. For the cycle
$v_{3,2}=s_4s_3s_2s_1s_0s_1s_2$ with residual rank two,
write the inner symbol as $(A,B)$ with $2k'+1$ entries.
For either ordering of the rows move $x\in A$ to
$y=x+3\notin B$ in the other row, after sufficiently many
shifts. These are all constituents, once each, with weight
$j=2(2+y-k')$ and compact degree
\[
       i=j+\#\{a\in A:a>x\}+\#\{a\in B:a>y\}.
\]
On a split Coxeter variety of type $B_2$ the cuspidal
coefficient is a single line with eigenvalue $-q$.
On a split open gallery the Frobenius eigenvalues for
principal series characters have positive real phase
\cite[Lemma~4.5 and its proof]{ZDegrees},
\cite[Corollary~3.3.4]{DMR}.

\subsection{Reflection groups and specialized Hecke algebras}

By Steinberg's theorem \cite[Theorem~1.2]{BroueBoston} the
pointwise stabilizer of a subset of a complex reflection
space is generated by the reflections whose hyperplanes
contain it. Hence the action off the reflecting hyperplanes
is free. The image of a small positive meridian at a
hyperplane $H$ has eigenvalue $\omega_H=\exp(2\pi i/e_H)$
on the normal line, where $e_H$ is the order of its pointwise
stabilizer.

The generic Hecke algebra of a complex reflection group $D$
has an invertible parameter for each pair consisting of a
hyperplane orbit and a residue modulo $e_H$. In characteristic
zero it is free of rank $|D|$ over this parameter ring
\cite[Theorem~1.3]{Etingof}. We will also use
\cite[Corollary~2.20 and Theorem~5.14]{GGOR} with the
convention of \cite[\S9]{GGORcorr}. With additive parameters
$k_{H,j}$, $k_{H,0}=0$, the Knizhnik--Zamolodchikov functor
identifies the quotient of the rational Cherednik category
$\mathcal O$ by the objects supported off the regular locus
with the modules for the Hecke algebra at parameters
$\omega_H^j\exp(2\pi i k_{H,j})$. Here $\mathcal O$ is the
category of finitely generated modules on which the
commuting Dunkl operators act locally nilpotently. A
sufficient condition for semisimplicity is that no two Euler
scalars differ by a nonzero integer. We give their formula
and apply this criterion in Section~\ref{sec:descent}.

\section{A one-sided flow for periodic ribbons}

Write $\Phi$ for the root system, $C$ for the open fundamental
chamber, $C_I$ for the relatively open face of type $I$, and
$S$ for the set of simple reflections. We work in the real reflection
space with an invariant scalar product. A diagram automorphism acts
orthogonally and preserves $C$. Use the two unit normals to each
reflecting hyperplane as roots, so diagram symmetries that interchange
root lengths act on $\Phi$. The notation $\underline{x}$ means the
positive lift of $x\in W$. Put
\[
 N=|\Phi^+|,\qquad h=|\Phi_I^+|,\qquad
 \Pi_I=\underline{w_0}^{\,2}\underline{w_I}^{\,-2}.
\]
An arrow from $I$ to $J$ is a positive reduced ribbon in the sense of
Digne--Michel \cite[\S5]{DM}. In particular, for a simple arrow $\underline{f}$
we have $f\Phi_J^+=\Phi_I^+$ with $f$ carrying the corresponding
simple systems onto one another. A cyclic move on
$\mathbf c\psi=\mathbf f\mathbf g\psi$ replaces it by
$\mathbf g\psi(\mathbf f)\psi$ at the target of $\mathbf f$.

\begin{lemma}[Moving to an eigenchamber]\label{lem:one-sided}
Suppose $I\ne S$, $d\geq 2$, $\psi^d I=I$, and
\[
 (\mathbf c\psi)^d=\Pi_I\psi^d,\qquad
 (\mathbf c\psi)^{\lfloor d/2\rfloor}
     \in\underline W\psi^{\lfloor d/2\rfloor}.
\]
There is a sequence of cyclic moves by $\psi^d$-stable simple
ribbons taking $\mathbf c\psi$ to $\underline{c'}\psi$ at $I'$.
The new element $\sigma'=c'\psi$ admits $v\in C_{I'}$ fixed by
$\psi^d$ with
\[
 (\sigma'+\sigma'^{-1})v=2\cos(2\pi/d)v.
\]
The reduced-power condition holds at every vertex of the sequence.
\end{lemma}

\begin{proof}
Put $\sigma=c\psi$ with $\mathbf c=\underline c$. Projection to the
reflection group gives $\sigma^d=\psi^d$. By \cite[Proposition~5.4]{DM}
the positive lift is a ribbon, so $\sigma\Phi_I^+=\Phi_I^+$.
Averaging a point of $C_I$ under the finite group generated by $\psi^d$
gives a point of the same relatively open face fixed by $\psi^d$.
For any such $u$, the cyclic word of signs of
$\langle\alpha,\sigma^j u\rangle$, $0\le j<d$, has a positive and a
negative run of lengths $\lfloor d/2\rfloor$ and $\lceil d/2\rceil$
in some order, for every $\alpha\in\Phi\setminus\Phi_I$.
Indeed, any $\lfloor d/2\rfloor$ consecutive steps form a minimal
gallery after expanding each step to a reduced expression. Hence
successive changes of a given sign are at least $\lfloor d/2\rfloor$
steps apart. There are at most two changes since the total is even
and $4\lfloor d/2\rfloor>d$. The sum over the $N-h$ hyperplanes
outside the subsystem is $d\ell(c)=2(N-h)$, so equality holds for
each. This is also the sign argument of \cite[Lemma~8.4]{DM}.
In the case $d=2$, $\sigma$ takes the face to its negative, and
$(u-\sigma u)/2$ proves the assertion.

Work on $U=\operatorname{Fix}(W_I)\cap\operatorname{Fix}(\psi^d)$.
It is $\sigma$-stable. Define $m$ and $\tau$ on $U$ by
\[
 (m,\tau)=
 \begin{cases}
 (d/2,\sigma),& d\ \text{even},\\
 (d,-\sigma^{(d+1)/2}),& d\ \text{odd}.
 \end{cases}
\]
In the even case restrict to the subspace $A$ of $U$ on which
$\sigma^m=-1$. Its intersection with $C_I$ is nonempty, since
$(u-\sigma^m u)/2$ still lies in that face by the sign rule.
In the odd case take $A=U$. In both cases $\tau^m=-1$ on $A$.
For $u\in A\cap C_I$ the signs of
$\langle\alpha,\tau^j u\rangle$ consist of $m$ consecutive pluses
and $m$ consecutive minuses. To see this in the odd case, write
$d=2r+1$. The signs at $2j$ and $2j+1$ are respectively $s_j$ and
$-s_{j+r+1}$ for the original word $s$. Starting the longer run at
$j=0$ and, if needed, changing all signs, one has $s_0=\cdots=s_r=+$
and $s_{r+1}=\cdots=s_{2r}=-$. The first $d$ new signs are then
positive, and the second $d$ are negative.

Let $u(t)=\exp(t\tau)u$. For each root outside $\Phi_I$, set
$x_j(t)=\langle\alpha,\tau^j u(t)\rangle$, with subscripts modulo
$2m$. These functions satisfy
\[
 x_j'=x_{j+1},\qquad x_{j+m}=-x_j.
\]
Until the next zero, all but the last positive term of a run
strictly increase. Thus only the last can reach zero, and it does
so with strictly negative derivative, since the following term is
the negative of the first positive term and $m\ge2$. Its antipode
crosses simultaneously in the opposite direction. The run pattern
therefore persists. Each compact time interval contains finitely
many crossings by analyticity and the nonzero initial values.
Consequently the $\sigma$-words retain the original two-run
property, also in the odd case by taking the even entries.

We now pass from the flow to ribbons. For a time off the walls let
$D=gC$ be the unique chamber incident to $u(t)$ on which all roots
of $\Phi_I^+$ are positive. Indeed, the reflecting hyperplanes
through $u(t)$ are precisely those of $\Phi_I$, and their chambers
are permuted simply transitively by $W_I$. The same characterization
gives $\psi^d(g)=g$. Write $I_g$ for the face type in $D$, so
$g\Phi_{I_g}^+=\Phi_I^+$. For $1\le j\le\lfloor d/2\rfloor$ one has
\[
 \operatorname{dist}(D,\sigma^j D)=2j(N-h)/d.
\]
Indeed for each hyperplane outside $\Phi_I$ the signs at positions
$i$ and $i+j$ differ for precisely $2j$ indices $i$ modulo $d$.
Sum over hyperplanes and use the equality of the $d$ distances by
$\sigma$-invariance. On $\Phi_I$ there is no change of sign.

At a crossing let $D'=g'C$ be the next chamber chosen by this
rule. Every root positive on $D$ and negative on $D'$ had index
zero last in its positive $\tau$-run. Thus it is negative on
$\sigma D$, since $\sigma=\tau$ for even $d$ and $\sigma=\tau^2$
for odd $d$, with $m\ge3$ in the latter case. This proves
\[
 \operatorname{dist}(D,\sigma D)=
 \operatorname{dist}(D,D')+\operatorname{dist}(D',\sigma D)
\]
even for simultaneous crossings. Set $f=g^{-1}g'$ and
$c_g=g^{-1}c\psi(g)$. The element $f$ carries the positive simple
system for $I_{g'}$ to that for $I_g$ and is reduced on both sides.
The distance identity makes $\underline f$ a prefix of
$\underline{c_g}$, and the equality of the distances at $D$ and
$D'$ shows that the cyclic move gives exactly
$\underline{c_{g'}}\psi$. The distance formula also proves the
assertion about reduced powers.

Finally let $P$ denote orthogonal projection on the real subspace
of $A$ for the pair of $\tau$-eigenvalues $\exp(\pm\pi i/m)$.
For every $\alpha\notin\Phi_I$, the first Fourier coefficient of
the sequence $x_j(0)$ is nonzero. In fact the $m$ points on the unit
circle corresponding to the positive run lie in an open semicircle,
and the negative run doubles their weighted sum by antipodality.
Consequently $\alpha P$ is a nonzero linear functional on $A$,
where $\alpha$ here denotes the functional given by the scalar
product. We may choose $u$ in the relatively open nonempty set
$A\cap C_I$ so that $\langle\alpha,Pu\rangle\ne0$ for every such
$\alpha$. Since $\tau^m=-1$, the maximal real part of its eigenvalues
is $\cos(\pi/m)$. Along $t_n=2\pi n/\sin(\pi/m)$ we obtain
\[
  e^{-t_n\cos(\pi/m)}u(t_n)\longrightarrow Pu .
\]
For large $n$ the face containing $u(t_n)$ is the face containing
$Pu$. Use the finitely many moves up to one such $t_n$ and set
$v=g^{-1}Pu$. Then $v\in C_{I_g}$ is fixed by $\psi^d$, and the
assertion follows from $\sigma=\tau$ or $\tau^2$ on $A$.
\end{proof}

\begin{theorem}[Reduction with prescribed angle]\label{thm:prescribed-angle}
Let $(\mathbf b\phi)^d=\Pi_I^k\phi^d$ with $I\ne S$, $k>0$ and
$\phi^d I=I$. Put $k_0=k/\gcd(k,d)$ and $d_0=d/\gcd(k,d)$.
After cyclic conjugation and changing the face type accordingly,
if $d_0=1$ the braid is $\Pi_I^{k_0}$. Otherwise there exist
$e,t\in\mathbb Z$ with $e k_0+t d_0=1$ and $e$ prime to the order of
$\phi$, and a primitive ribbon $\mathbf c\psi$, $\psi=\phi^e$, such that
\[
 (\mathbf c\psi)^{d_0}=\Pi_I\psi^{d_0},\qquad
 \mathbf b\phi=(\mathbf c\psi)^{k_0}\phi^{td_0}.
\]
For $\sigma=c\psi$ there is $v\in C_I$ fixed by $\phi^{d_0}$ with
$(\sigma+\sigma^{-1})v=2\cos(2\pi/d_0)v$.
In particular if $2k\le d$, $\mathbf b=\underline b$ and
$(b\phi+(b\phi)^{-1})v=2\cos(2\pi k/d)v$.
\end{theorem}

\begin{proof}
Apply \cite[Corollary~5.5]{DM} to reduce the fraction first.
For $d_0>1$ use their Lemma~3.16 to take $e=-d'$ and $t=k'$ in
the notation of that corollary. It gives the displayed primitive
factorization. By their Proposition~5.4 and the proof of their
Corollary~5.6 one can arrange the reduced-power hypothesis of
Lemma~\ref{lem:one-sided}. In detail, the positive conjugator
in their Proposition~5.4 is fixed as a whole by $\psi^{d_0}$,
as observed immediately after that proposition. Thus it is
fixed by $\phi^{d_0}$ and conjugates the $k_0$th power with the
final $\phi^{td_0}$ attached. This conjugation is cyclic by
\cite[Proposition~3.9 and the twisted version following it]{DM},
since the $d_0$th power contains the ribbon Garside map, the
positive lift of $w_I^{-1}w_0$.
Now apply Lemma~\ref{lem:one-sided}. Its prefixes are fixed
by $\psi^{d_0}$, hence by $\phi^{d_0}$, since $e$ is prime to the
order of $\phi$. If $\mathbf f$ is such a prefix, then conjugating
$(\mathbf c\psi)^{k_0}\phi^{td_0}$ by $\mathbf f$ is again a cyclic
move, because the same prefix divides the positive part of that
power and $\mathbf f$ commutes with the final automorphism.
Finally, $\phi^{d_0}$ commutes with $\sigma$ and fixes $v$, so the
last assertion follows by taking the $k_0$th power on the two
conjugate eigenspaces. The reduced-power condition gives simplicity.
\end{proof}

\section{Transport in the maximal eigenspace}\label{sec:angles}

We construct the operators needed below directly on the complement
of the hyperplanes. This construction uses no presentation of the
centralizer of a periodic braid. It is useful in the presence of
coefficients, since it keeps track of transport on the covering
variety. Compare the rotation construction of
\cite[Remark~86.8 and Lemma~87.2]{BZ}.

\subsection{Markings by chambers}

Use $E$ for the complexification of the real reflection space.
Suppose $(I,\mathbf b\phi)$ is non-extendable, put
$\gamma=2\pi k/d$, $\zeta=\exp(i\gamma)$ and $g=b\phi$, where $b$
is the image of $\mathbf b$. Put
\[
 V=\ker(g-\zeta),\qquad C=N_W(V)/W_I,\qquad
 V^\circ=V\setminus\bigcup_{\alpha\notin\Phi_I}\ker(\alpha|_V).
\]
The case $I=S$ has trivial relative group and needs no construction.
By \cite[Theorem~8.3, Lemmas~8.6--8.7 and Corollary~8.8]{DM}, $V$ is
maximal, $W_I$ is its pointwise stabilizer, and every class in $C$ has a
unique representative preserving $\Phi_I^+$. These representatives
form a group and commute with $g$. The reflection subquotient theorem
\cite[Theorem~1.1]{LS} identifies $V^\circ$ with the regular locus for
the reflection group $C$. In particular $C$ acts freely there.

If $x\in V^\circ$ and $\operatorname{Re}x$ lies on no wall outside
$\Phi_I$, let $D(x)$ be the chamber specified by its signs and by
positivity on $\Phi_I^+$. We call such an $x$ admissible. Write
$D(x)=aC_0$, where $C_0$ is the fundamental chamber. Its face has
type $I_a$ with $a\Phi_{I_a}^+=\Phi_I^+$. An arc of increasing
argument of length at most $\pi$ from $x$ to $x'$ with admissible
endpoints and $D(x')=a'C_0$ gives the simple ribbon
$\underline{a^{-1}a'}$. Indeed, each root outside the subsystem
changes sign at most once and roots of the subsystem are kept
positive. The ribbon maps the simple system of the terminal face
to that of the initial face. For a longer arc use a subdivision
with admissible endpoints. Refinement does not change the product,
since lengths add on each short arc. There are only finitely many
excluded angles on a bounded interval.

Denote by $\mathbf b_x$ the product for the angle $\gamma$.
The chamber at the end is $gD(x)$, since $gx=\zeta x$ and $g$
preserves $\Phi_I^+$. Thus the terminal face has type $\phi I_a$.
At every admissible point $\phi^d x=g^d x=x$, so the
uniquely marked chamber gives $\phi^d(a)=a$. In the coordinates
of that chamber we relabel the face type as $I$.
The initial marking can be chosen so that $\mathbf b_x\phi$ is
obtained from $\mathbf b\phi$ by cyclic moves. In fact, use
Theorem~\ref{thm:prescribed-angle} and change coordinates to its
final chamber. For $d_0>2$ the real vector $v$ there is the real
part of an eigenvector of $\sigma$ for $\exp(2\pi i/d_0)$ fixed
by $\phi^{d_0}$, by projection onto the pair of conjugate
eigenspaces. For $d_0=2$ take $v$ itself. One arc of angle
$2\pi/d_0$ then gives the simple lift $\mathbf c$. The succeeding
arcs give its $\psi$-translates, since $\sigma$ preserves the
positive system of the subsystem. Their product is exactly the
positive part in Theorem~\ref{thm:prescribed-angle}. For $d_0=1$
take a $\phi$-fixed vector in the relatively open face. Two
half-turns give $\Pi_I$, by the parabolic Garside formula in
\cite[\S5]{DM}. These choices also show that the initial point
lies in $V^\circ$.

\begin{lemma}[Angular transport]\label{lem:angular}
The cyclic maps of \cite[Definition~7.21]{DM} and their inverses on
cohomology give a representation of $B(C)$ on the compactly
supported cohomology of the cover, commuting with $\Gamma$. A
loop lifting from $x$ to $cx$ acts on the right Levi group through
the lift of its product of ribbons. Its Weyl image is the
representative of $c$ preserving $\Phi_I^+$, in the coordinates of
the initial chamber. Replacing $F$ by $F^r$ and the ribbon by the
concatenation of its $r$ successive translates uses the same transport prescription and prefix labels whenever $(b\phi)^r=b\phi$ and $\phi^r=\phi$ on the
reflection space.
\end{lemma}

\begin{proof}
For each real number $t$, use the open set of $x$ for which
$x_t=e^{it}x$ is admissible. On it take the locally constant
collection of cohomology spaces of the covers for
$\mathbf b_{x_t}\phi$ in the coordinates of $D(x_t)$. Local
constancy follows by using the same subdivision nearby.
For two angles $s<t$ with $t-s<\min(\gamma,\pi)$ the arc from
$x_s$ to $x_t$ is a prefix. Moving it to the end gives precisely
$\mathbf b_{x_t}\phi$ because its translate by $\gamma$ is its
$g$-translate. Use pullback by this cyclic map from the space for
$t$ to that for $s$. For an arbitrary ordered pair of angles
subdivide into intervals of this kind. The composition for a
subdivision of one short interval is the pullback for its whole
prefix. This holds on covers as well, since one can insert all the
intermediate cosets and then shift the resulting list
\cite[Theorem~6.2 and Lemma~7.11]{DM}. Consequently common
refinement proves independence of the subdivision. For the reverse
order take the inverse. These transition maps are locally constant,
and satisfy the cocycle condition by ordering three real angles.
The angles here are real numbers, with no identification modulo
$2\pi$.

This glues a local system. Simultaneous translation of the marked
chambers by the positive-system-preserving representative of $c$
leaves all the relative ribbons unchanged and commutes with $g$.
Thus the system descends to $V^\circ/C$. We multiply paths in
order of travel and transport by pullback from the final fibre to
the initial fibre. For a lift from $x$ to $cx$, use angle zero at
both endpoints and a constant admissible angle on each piece of a
subdivision. Such a subdivision exists by compactness. The chamber
is constant on each piece. At a change from chamber $a_i C_0$ to
$a_{i+1} C_0$ the Weyl label is $a_i^{-1}a_{i+1}$, also when an
inverse transition is used. If $\widetilde c$ is the representative
preserving $\Phi_I^+$, then $a_{\rm last}=\widetilde c a_0$, so the
labels multiply to $a_0^{-1}\widetilde c a_0$. Equivariance for
the covering groups follows from \cite[Lemma~7.22]{DM}. For the repeated
gallery use the same short intervals. Each prefix moves past the
whole repeated gallery and ends as its $F^r$-translate. Thus the
formula is the same on each chart, with the new endpoint condition.
\end{proof}

We record how to compare two markings of the same angle. Choose
$h\in W$ taking the first maximal eigenspace $V$ to the second
$V'$ by \cite[Lemma~3.1]{LS} and \cite[Theorem~6.2(iii)]{SpringerReg}.
Conjugation then carries $W_I$ to $W_{I'}$, since these are the
pointwise stabilizers. Multiply $h$ on the left by the unique
element of $W_{I'}$ taking $h\Phi_I^+$ to $\Phi_{I'}^+$. This
adjustment leaves its restriction to $V$ unchanged. Now $hgh^{-1}$
and $g'$ both preserve $\Phi_{I'}^+$ and act as $\zeta$ on $V'$.
Their quotient lies in $W_{I'}$ and preserves its positive system,
so $hgh^{-1}=g'$. The translated marking therefore has the same
relative ribbons. Any two markings can now be linked by cyclic
moves and their inverses, since the complement of finitely many
complex hyperplanes in $V'$ is path connected. The inverse on
cohomology is unambiguous because a forward move induces an
equivalence of \'etale sites.

\subsection{A meridian and its rank-one gallery}

\begin{lemma}\label{lem:local-meridian}
Let $H$ be a reflecting hyperplane of $C$. Write $W_J=C_W(H)$
for its pointwise stabilizer after conjugation into standard
position, so $I\subseteq J$. The following statements hold.
\begin{enumerate}
\item In a marking close to $H$, the ribbon has a factorization
$\mathbf v\mathbf w$ with $\mathbf w$ an outer ribbon from $J$ to
$\phi J$. Put $\psi=w\phi|_{E_J}$, with $E_J$ the span of
$\Phi_J$. The inner ribbon $\mathbf v\psi$ is non-extendable
of angle $\gamma$ in $W_J\psi$ at $I$ and has relative rank one.
\item If the scalar $\exp(2\pi i/e)$ on $U=V\cap E_J$ belongs to
the pointwise stabilizer of $H$ in $C$, rotation around $H$
through $2\pi/e$ acts by the corresponding rotation on the inner
cover and by the identity on the outer factor in the contracted
product of \cite[Proposition~7.19]{DM}. This includes $e=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
The stabilizer $W_J$ is parabolic, since the common stabilizer of a
complex subspace is the stabilizer of a generic real linear
combination of the real and imaginary parts of a basis. The element
$g$ preserves $H$ and normalizes $W_J$. Thus it preserves the
orthogonal decomposition by $E_J$. A lift of any nonidentity
element of the pointwise stabilizer of $H$ in $C$ lies in $W_J$.
It fixes $E_J^\perp$ pointwise and does not fix $V$ pointwise.
Thus $V\cap E_J^\perp=H$ and
$V=H\oplus U$ with $\dim U=1$. We have
\[
 C_C(H)=N_{W_J}(U)/W_I.
\]
Indeed an element pointwise fixing $H$ has a lift in $W_J$, and
inside $W_J$ preserving $V$ amounts to preserving $U$.

Take $x=x_0+\epsilon y$ with $x_0\in H$ and $y\in U$ such that
their real parts avoid all the walls not containing the respective
spaces. Use $x_0=0$ when $H=0$. For small $\epsilon>0$ the
chamber is determined first by $\operatorname{Re}x_0$, then by
$\operatorname{Re}y$ inside the subsystem, and finally by
$\Phi_I^+$. Choose this chamber as fundamental. Write $g=vw\phi$
with $v\in W_J$ and $w$ left $J$-reduced. Then $w\phi$ preserves the
positive system of $J$. The $\zeta$-eigenspace of $v\psi$ in $E_J$
is $U$. It is maximal there, since a larger one, added to $H$,
would contradict maximality in $E$. Its pointwise stabilizer in
$W_J$ is $W_I$.

To verify the factorization on braids, subdivide the arc through
$\gamma$ into short arcs with all indicated real parts admissible
at the subdivision points. A single sufficiently small $\epsilon$
works at all these points. Write the marked chambers as $a_i C_0$
and the types of the large faces from $x_0$ as $J_i$. Factor
$a_i^{-1}a_{i+1}=v_i r_i$ with $v_i\in W_{J_i}$ and $r_i$ left
$J_i$-reduced. Then $r_i$ takes the positive system of $J_{i+1}$
to that of $J_i$ and the factorization is length additive. Move
the inner factors to the left using the intertwining relations
of ribbons. With $p_i=r_0\cdots r_{i-1}$, their successive
images are $p_i v_i p_i^{-1}$ in $W_J$. The chambers in $E_J$
given by $a_i p_i^{-1}\in W_J$ are exactly those marked by the
rotating $y$. Each inner step therefore uses its simple lift,
and their product is the angular ribbon $\mathbf v$. The other
steps give the angular ribbon $\mathbf w$ for $x_0$, with all
roots of $J$ kept positive in its marking. The same assertion
holds at $x_0=0$ with $\mathbf w=1$. The new fundamental
chamber is marked by an admissible point, so its change of
coordinates is fixed by $\phi^d$. In these coordinates
$g^d=\phi^d$ still holds. As $\phi^d$ fixes $H$ pointwise,
it preserves $W_J$ and hence $J$. Now $(w\phi)^d$ and $\phi^d$
both preserve $\Phi_J^+$ and differ by a product of conjugates
of $v$ in $W_J$. They are therefore equal.
The inner arc is periodic
since rotating $d$ times gives $k$ full turns, and its
non-extendability follows from maximality and the pointwise
stabilizer criterion in \cite[Theorem~8.3]{DM}.

Finally on $x_0+\epsilon e^{is}y$, $0\le s\le 2\pi/e$, use
successive angular charts as in Lemma~\ref{lem:angular}. Choose a
subdivision into intervals shorter than $\min(\gamma,\pi)$ with
the inner real parts admissible at each endpoint. On each interval
starting at $s_0$ take the compensating angle $s_0-s$, so the
rotated inner vector stays constant. Subdivide further so that
the real parts of the rotated $x_0$ retain their signs outside
$\Phi_J$. The chart is therefore constant along this interval.
At its right endpoint the transition back to angle zero is the
positive prefix for that inner arc, entirely in $W_J$. The cocycle
argument of Lemma~\ref{lem:angular} applies also to a continuously
varying admissible chart, by locally comparing with a fixed angle
in the same chamber. For each such prefix the contracted product
formula of \cite[Proposition~7.24]{DM} identifies the map on the
cover with the identity on the outer cover times the inner cyclic
map. At the last endpoint the chamber identification is precisely
that of the indicated scalar in $C_C(H)$. This proves (2).
\end{proof}

\begin{example}[A change of chamber]
Let $W=\mathfrak S_8$, let $s_i=(i\,\,i+1)$, and put
\[
 I=\{s_5\},\qquad \phi=1,\qquad c=(1\,3\,7)(2\,8\,4).
\]
No vector in $C_I$ satisfies $(1+c+c^{-1})v=0$. The sum on
each three-cycle would have to vanish, although
$v_1>v_2$, $v_3>v_4$ and $v_7>v_8$. In contrast, for
$c'=s_1cs_1$ the vector
\[
          v=(9,6,4,2,0,0,-10,-11)
\]
lies in $C_I$ and satisfies $(1+c'+c'^{-1})v=0$.
For $\zeta=\exp(2\pi i/3)$ take
$x=v+i(\cos(2\pi/3)v-c'v)/\sin(2\pi/3)$, so that $c'x=\zeta x$.
The three successive arcs of angle $2\pi/3$ give
$\underline{c'}^{\,3}=\Pi_I$ by the chamber calculation.
The one-line forms of $c$ and $c'$ are
$[3,8,7,2,5,6,1,4]$ and $[8,3,7,1,5,6,2,4]$.
Both have length $18$ and $s_1c=c's_1$ has length $17$.
As $s_1$ commutes with $\Pi_I$, this proves
$\underline c^{\,3}=\Pi_I$. Moving its prefix $s_1$ to the
end is precisely the change to $c'$.
\end{example}

\section{The coefficient stabilizer}\label{sec:coeff-stabilizer}

For an $e$-cuspidal unipotent pair the reflection-group
assertion is already part of \cite[Theorem~5.7]{BroueBoston}.
The additional requirements here concern the arrangement inside
the fixed eigenspace, the local orders and the actual action on
the coefficient. In particular, Malle's extension theorem for inertia
groups in the full automorphism group \cite{MalleExt} concerns
a different target from the semidirect product for the pinned
action used below.

We give the argument for an irreducible Weyl group with an ordinary
Frobenius map.  For an exceptional isogeny the nonzero maximal
eigenspaces in the tables of \cite[\S10.2]{DM} have trivial pointwise
stabilizer, so the Levi is a torus.  If the eigenspace is zero then
$C=1$ and there is nothing to check.

The tables for $\exp(2\pi i/e)$ also apply to any primitive
$e$th root. For ordinary diagram actions use Galois conjugacy
in a rational root basis. The same elements of $W$ normalize
the eigenspace or fix it pointwise after conjugating the
eigenvalue. For an exceptional isogeny use simple coroots.
The normalized action has entries in $\sqrt p\,\mathbb Q$,
so conjugation changes the operator by at most a sign.
The sign preserves the coset because $-1$ lies in each of
$W(B_2),W(G_2),W(F_4)$.

\begin{proposition}\label{prop:coeff-stabilizer}
The pinned action on $M$ of loops of ribbon transports in
Lemma~\ref{lem:angular} factors through
$C=N_W(V)/W_I$.  For every irreducible unipotent character $\theta$
of $M$, the group
\[
 C_\theta=\{v\in C:\theta({}^vm)=\theta(m)\text{ for every }m\in M\}
\]
is a reflection group on $V$ with the same reflecting hyperplanes as
$C$.  The character $\theta$ extends to $M\rtimes C_\theta$.  Moreover
$B(C_\theta)$ identifies with the inverse image of $C_\theta$
in $B(C)$.
\end{proposition}
\begin{proof}
Choose the standard Tits representatives of the simple generators
from an $F$-compatible pinning, first in the simply connected cover
of the derived group and then in $G$.  A ribbon $u$ acts by the
pinned map on the corresponding derived Levi subgroups.  Indeed
$us=s'u$ for corresponding simple generators, hence
$\dot u\dot s\dot u^{-1}=\dot s'$.  The ribbon carries the positive
simple root to the positive simple root.  If on the associated
one-parameter groups the two root coordinates are multiplied by
$\lambda,\lambda^{-1}$, then the matrix of $\dot s$ in the target
rank-one group becomes
$\left(\begin{smallmatrix}0&\lambda\\-\lambda^{-1}&0\end{smallmatrix}\right)$.
Equality with $\dot s'$ gives $\lambda=1$.  Performing the calculation
in the simply connected group avoids any ambiguity from a central
quotient. The calculation applies to every simple ribbon and hence
to products and inverses along a gallery. On the maximal torus
such a product acts by its Weyl element. For a loop, that element
preserves the positive system on $I$ and is uniquely determined
by its coset modulo $W_I$. Two products with the same Weyl
element consequently agree on the torus and on every simple
positive and negative root group. These generate $L_I$. This gives
an action of $C$ on $L_I$. The relation $ub=b\phi(u)$ proves
commutation with $F_I$ on the torus and identifies the same
permutation of simple root groups in the two composites. On their
pinned coordinates the composites are the same power maps, so
the action restricts to $M$.

Any element acting trivially on the diagram of $I$ acts trivially on
the adjoint quotient of the Levi.  The corresponding automorphism of
$M$ sends every element into its own coset modulo $Z(L_I)^{F_I}$.
This central subgroup acts trivially in $\theta$, as is seen on the
ordinary flag varieties defining unipotent characters.  In particular
the stabilizer contains the kernel of the diagram action.  If the
image of $C_\theta$ on the diagram is cyclic, choose an intertwiner
for a lift of its generator.  Its power of order the size of the image
is scalar by Schur's lemma.  Rescale the intertwiner to make this
power the identity and use the resulting representation of the cyclic
image as the operators of $C_\theta$.  This extends $\theta$.

We check the diagram images and the arrangements.  In type $A_{n-1}$
put $h=\operatorname{ord}(\epsilon\zeta)$ with $\epsilon=1$ in
the split and $-1$ in the unitary case.  The eigenspace is obtained
by taking as many disjoint $h$-cycles as possible, with the remaining
$u<h$ coordinates zero.  This uses the realization of the unitary
diagram as minus the longest permutation.  For $h>1$ the pointwise
stabilizer acts on the remaining coordinates as $S_u$.
A normalizing permutation preserving its positive roots is the
identity on those coordinates.  For $h=1$ the pointwise stabilizer
is trivial.  Thus $C_\theta=C$.

In types $B_n,C_n,D_n,{}^2D_n$ put
$h=\operatorname{ord}(\zeta^2)$ and $s=\zeta^h\in\{1,-1\}$.
A signed cycle supporting an eigenvector of eigenvalue $\zeta$
has length at least $h$ and, at that length, sign $s$.  Take
$r=\lfloor n/h\rfloor$ such cycles, except that in type $D$
one must decrease $r$ by one if $h\mid n$ and $s^{n/h}$
is different from the prescribed total sign of the coset.
These choices are maximal by the length bound and the sign
condition.  The remaining $u=n-hr$ coordinates are zero on $V$.
In the exceptional case $u=h$ one can take a cycle there of
sign $-s$.  Coordinates on a supporting cycle are distinct up to
sign at a nonzero vector on its eigenline, so the pointwise
stabilizer is the Weyl group on the remaining coordinates.
The normalizer permutes the $r$ supporting lines, with multipliers
in $\langle\zeta,-1\rangle=\mu_{2h}$.  Each multiplier is realized
by a power of the cycle followed if necessary by changing all its
signs.  In types $B,C$ the normalizer acts by the Weyl group on the
remaining coordinates, and the positive-system representative acts
there as the identity.  This again gives $C_\theta=C$.

In type $D$ the parity of the signs on a supporting cycle equals the
$h$th power of its multiplier.  This holds for the cycle and for the
simultaneous sign change, hence for every multiplier.  Permuting
whole cycles in identical coordinates adds no signs.  With $u=0$
one obtains $G(2h,2,r)$ and the pointwise stabilizer is trivial.
With $u>0$ one can correct the parity by a sign on a remaining
coordinate, giving $C=G(2h,1,r)$.  Here $G(m,p,r)$ denotes the
monomial group with entries in $\mu_m$ whose product of nonzero
entries belongs to $\mu_{m/p}$.  The action on the residual diagram
factors through the parity of the correction, since even signed
permutations there are the residual Weyl group.  This also covers
$D_2$ and $D_4$. Either $C_\theta=C$ or
$C_\theta=G(2h,2,r)$. In the second case $u\geq2$, since a single
unused coordinate supports no root. Also $u\le h$, so $h\geq2$.
Both groups have all coordinate hyperplanes and all hyperplanes
$x_i=\xi x_j$ with $\xi\in\mu_{2h}$.  Indeed diagonal reflections
of order $h$ already give the coordinate hyperplanes in the smaller
group, and the twisted interchanges are present in both.  They
generate the smaller group together with those diagonal reflections,
since products of twisted interchanges give all two-coordinate
diagonal matrices with reciprocal entries.

In exceptional types the list with $V\ne0$ and $I\ne\varnothing$
is as follows.  The order in the middle column is the order of
$\zeta$, which can be smaller than the chosen period $d$.
The table follows from \cite[\S10.2, pp.~69--71]{DM}, with the
orders of the cyclic groups given by the degrees of the reflection
coset.
\[
\begin{array}{c|c|c|c}
  \text{type}&\operatorname{ord}(\zeta)& W_I&C\\ \hline
  E_6&5&A_1&\mathbb Z/5\\
  {}^2E_6&10&A_1&\mathbb Z/5\\
  E_7&5,10&A_2&\mathbb Z/10\\
  E_7&8&A_1^3&\mathbb Z/8\\
  E_7&12&A_1^3&\mathbb Z/12\\
  E_7&4&A_1^3&G_8\\
  E_8&7,14&A_1&\mathbb Z/14\\
  E_8&9,18&A_2&\mathbb Z/18
\end{array}
\]
In each cyclic case the image on the diagram has order at most
three.  The coefficient stabilizer is therefore a nontrivial cyclic
group on a line.  Its only reflecting hyperplane is the origin.

For $E_7$ at order four we give coordinates.  Take the roots of
$E_8$ perpendicular to $e_7+e_8$ in the usual orthonormal basis,
and put
\[
              V=\{(0,0,x,ix,y,iy,0,0):x,y\in\mathbb C\}.
\]
A product of two quarter turns realizes the eigenvalue $i$, and
the inverse realizes $-i$.  This space is maximal by the degrees
$8,12$ divisible by four, and $|C|=8\cdot12=96$.
The perpendicular roots are the three orthogonal pairs through
$e_1-e_2,e_1+e_2,e_7-e_8$.  The pointwise stabilizer of these three
vectors in $W(E_7)$ is the Weyl group of the perpendicular subsystem
$D_4$ on coordinates $3,\ldots,6$.  This uses the pointwise
stabilizer theorem \cite[Theorem~1.2]{BroueBoston}.  Intersecting it
with the normalizer of $V$ gives $G(4,2,2)$ of order $16$, by the
signed-cycle description above.  This is the kernel of the
permutation action of $C$ on the three positive roots.  The action
is thus onto $S_3$.  The element acting by $\zeta$ has the indicated
representative in $D_4$, so the residual diagram is split.

The unipotent labels are triples from $\{1,\mathrm{St}\}$, acted on
by permutation.  To see this directly, the complete flags of the
Levi form a product of three projective lines.  In each factor the
identity position gives the rational points and the other position
their complement.  The compact-support exact sequence of the
complement gives only the trivial representation and the augmentation
summand of the permutation representation on the rational points.
The latter is irreducible by double transitivity, even on restriction
to $\mathrm{SL}_2(q)$.  Thus these tensor products remain irreducible
and distinct on the image of the rational simply connected derived
group, and give precisely the claimed labels.  The operators
permuting equal tensor factors extend the coefficient to the
preimage of its stabilizer in $S_3$.

If the labels are not all equal, this stabilizer is conjugate to the
subgroup permuting the first two roots.  Its preimage in $C$ is
$G(4,1,2)$.  Indeed each signed permutation on coordinates
$3,\ldots,6$ normalizing the two lines as a pair, with independent
quarter turns, can be corrected to even parity by a sign on $e_2$.
This realizes $G(4,1,2)$ of order $32$ in the required preimage,
which has that order.  The six lines $x=0$, $y=0$, $x=\xi y$
for $\xi^4=1$ are already reflecting hyperplanes of $G(4,2,2)$.
They exhaust the hyperplanes of $C$, since every such hyperplane
is a restriction of a root hyperplane
\cite[proof of Lemma~87.2]{BZ}.  For the roots with half-integral
coordinates the assertion follows from
$(\pm1\pm i)/(\pm1\pm i)\in\mu_4$, and the roots with two
nonzero integral coordinates give the same list.

The point stabilizer theorem \cite[Theorem~1.2]{BroueBoston}
for complex reflection groups gives
free actions of both groups on the common complement $V^\circ$.
The covering $V^\circ/C_\theta\to V^\circ/C$ identifies the
fundamental group upstairs with the inverse image of $C_\theta$
under the monodromy map $B(C)\to C$.
\end{proof}

\begin{example}[The local orders at an unequal triple]\label{ex:E7orders}
The change from $G_8$ of order $96$ to $G(4,1,2)$ of order $32$
is the example following \cite[Theorem~5.7]{BroueBoston}. We
compute its effect on the local braid generators.
In the order-four case of $E_7$ put
$r_1=e_1-e_2$, $r_2=e_1+e_2$, $r_3=e_7-e_8$.
Take $\theta=(1,1,\mathrm{St})$ in this order.
Write $e_H(D)$ for the order of the pointwise stabilizer of
a line $H$ in a group $D$ and $K_0=G(4,2,2)$ for the diagram kernel.
We obtain
\[
\begin{array}{lccc}
\toprule
H &e_H(K_0)&e_H(C_\theta)&e_H(C)\\
\midrule
x=0\ \text{or}\ y=0 & 2&4&4\\
x=\xi y,\quad \xi^4=1 &2&2&4\\
\bottomrule
\end{array}
\]
Indeed the first two columns follow by writing the diagonal and
off-diagonal monomial matrices that fix the line pointwise. Each
of the three preimages of a transposition subgroup of $S_3$ has,
by conjugacy, exactly two lines of local order four. These three
pairs are disjoint. A pointwise stabilizer in $C$ is cyclic and
has at most one subgroup of order four. If two preimages gave
order four on the same line, this subgroup would lie in their
intersection $K_0$, contradicting the first column. Thus every
line has a pointwise stabilizer whose cyclic diagram image contains
a transposition. This image has order two, proving the last column.
In particular the meridian for a diagonal line in the coefficient
quotient lifts the square of the corresponding meridian in the
full quotient, up to a change of base path.
\end{example}

\subsection{Several components and the central torus}\label{sec:products}

We detail the passage to general reductive groups. The action of
the finite Weyl group on the central torus is trivial. One takes
the reflection representation on the root span for eigenspaces,
adding the central summand only when computing torus orders.
Let $H$ be a connected reductive group with Steinberg map
$\Psi$ and let $\bar H$ be its adjoint group. Pullback along
$H^\Psi\to\bar H^\Psi$ identifies unipotent characters on the two
groups, compatibly with pinned automorphisms. Here is a proof
that avoids any requirement of surjectivity on rational points.
Write $r$ for this pullback. The flag varieties are identical,
so $r$ takes each toral character with trivial coefficient to
the corresponding one. Toral orthogonality makes it an isometry
on their span. By \cite[(1.31) and Proposition~1.36]{BMM} and
\cite[\S3.3.23]{DMR} for the exceptional isogenies, the uniform
projection recalled in Section~\ref{sec:prelim} preserves degrees.
For a permuted product one applies the return-map argument below
to the adjoint factors. It follows that this span contains
$U=\sum_\alpha \alpha(1)\alpha$, the sum over the unipotent
irreducibles of $\bar H^\Psi$ with their dimensions. Indeed if
$P$ is the orthogonal projection onto this span, then
$\langle P\alpha,U\rangle=(P\alpha)(1)=\alpha(1)$ for every
unipotent $\alpha$. Since both $PU$ and $U$ are supported on
unipotent characters, self-adjointness gives $PU=U$. Thus
\[
 0=\|rU\|^2-\|U\|^2
 =\sum_{\alpha,\beta}\alpha(1)\beta(1)
       \bigl(\langle r\alpha,r\beta\rangle-\delta_{\alpha\beta}\bigr).
\]
Every summand is nonnegative since $r\alpha$ is an actual
nonzero character. Consequently the pullbacks are irreducible
and distinct, and they exhaust the unipotent characters by the
toral definition. In particular $Z(L_I)^{F_I}$ acts trivially
on every unipotent coefficient of $M$.

The adjoint group splits as the product over the orbits of
simple factors. Its rational points on one orbit are identified
with those of one factor for the return map by projection.
This identification preserves unipotence. In fact every torus
type is twisted conjugate to a tuple with just its last entry
possibly nontrivial, by successively moving the other entries
around the cycle. The corresponding flag conditions determine
all but one flag, and the remaining condition is exactly the
toral position for the return map. Forgetting the determined
flags gives the same cohomology, since the maps needed to go
back involve only isogenies bijective on geometric points and
their inverses on perfections. Every return type occurs.
This also reduces uniform projection on a permuted product to
uniform projection on the individual return groups.

For $m$ factors in one orbit write the diagram action in the form
$(x_1,\ldots,x_{m-1},\phi_0 x_0)$, using indices starting at
zero. By conjugation the Weyl component can be placed entirely
in the last factor \cite[Lemma~10.2]{DM}. Denote that component
by $b_0$ and the Weyl group of one factor by $W_0$. The
$\zeta$-eigenspace is
\[
  \{(x,\zeta x,\ldots,\zeta^{m-1}x): x\in U_0\},
   \qquad U_0=\ker(b_0\phi_0-\zeta^m).
\]
Maximal dimension is equivalent to maximal dimension of $U_0$,
since $b_0$ ranges over $W_0$. Put $J_0=C_{W_0}(U_0)$ for the
pointwise stabilizer. The pointwise stabilizer upstairs is
$J_0^m$. The setwise stabilizer consists of the tuples from
$N_{W_0}(U_0)^m$ having the same restriction to $U_0$ in every
factor. If $U_0=0$, then $J_0=W_0$ and this orbit contributes
the trivial relative group.

Transport the positive system of the pointwise stabilizer
along with the Weyl components. It becomes the same in every
factor, since $g$ preserves this system and the first $m-1$
transports have identity Weyl component. Hence the unique
representative of a normalizer class preserving that system is
$(h,\ldots,h)$. The element $h$ commutes with $b_0\phi_0$,
since the two conjugate actions preserve the chosen positive
system, agree on $U_0$ and differ by an element of $J_0$.
Apply the adjoint reduction above to the Levi. On each orbit of
ambient factors, projection identifies the rational points of
the corresponding factors of $L_I/Z(L_I)$ with the rational
points of the adjoint Levi for the return map. The action there
is the pinned action of $h$. Pullback gives the action on the
unipotent labels of $M$. Changing the
positive system conjugates this description by the pointwise
stabilizer.

Thus the assertion of Proposition~\ref{prop:coeff-stabilizer}
holds componentwise for every orbit. The relative groups on
different orbits form a direct product, their actions on
unipotent labels are independent, and the extensions are tensor
products pulled back to the rational Levi. The pinning computation
in the proposition also works for an exceptional return map
by choosing the representatives equivariantly on the simply connected
cover as in \cite[Proposition~7.14]{DM}. The coordinates for
the root groups may be chosen so the isogeny acts by powers of
the characteristic followed by the diagram action, by rescaling
around each orbit of simple roots. This proves the asserted
factorization of the action for all the groups used above.

\begin{example}[A stabilizer of index two]
In type $\,{}^2D_4$ use coordinates in which $\phi$ changes
the sign of $e_4$. Take the subset $I$ with simple roots
$e_3-e_4,e_3+e_4$, and put
\[
 \zeta=i,\qquad
 g(x_1,x_2,x_3,x_4)=(x_2,-x_1,x_3,x_4),\qquad b=g\phi.
\]
The line $V=\mathbb C(1,i,0,0)$ is maximal. Indeed two
independent $i$-eigenvectors would require two negative
two-cycles, whose total sign is positive, whereas $W\phi$
has negative total sign. The real part after multiplication
by $\exp(-\pi i/6)$ lies in $C_I$. The quarter-turn gives
the simple ribbon $\underline b$ of length five and
$(d,k)=(4,1)$. Its relative group is cyclic of order four,
generated by the image of $b$, since a signed permutation
can act on the line only by a fourth root of unity.
The map $g$ fixes both residual simple roots, while $b$
exchanges them. Hence the two adjoint factors of the
rational Levi are split, and $\theta=1\boxtimes\mathrm{St}$
has stabilizer $\langle b^2\rangle$ on $V$. The positive
generator of its braid group maps to the square of the
positive generator for the full relative group.
In Figure~\ref{fig:meridian} the two quotient maps are both
squaring maps in the indicated coordinates. The lift starts
at $1$ and ends at $-1$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\foreach \x in {0,4.25,8.5}{
  \draw[black!35] (\x,0) circle (.88);
  \draw[black!55,fill=white] (\x,0) circle (.04);
}
\draw[->,ink,very thick] (.88,0) arc(0:90:.88);
\draw[->,refblue,very thick,dashed] (0,.88) arc(90:180:.88);
\foreach \a/\l/\pos in {0/1/right,90/i/above,180/{-1}/left}{
  \fill[ink] (\a:.88) circle (.04) node[\pos] {$\l$};
}
\draw[->,ink,very thick] (5.13,0) arc(0:180:.88);
\draw[->,refblue,very thick,dashed] (3.37,0) arc(180:360:.88);
\fill[ink] (5.13,0) circle (.04) node[right] {$1$};
\fill[ink] (3.37,0) circle (.04) node[left] {$-1$};
\draw[->,ink,very thick] (9.38,0) arc(0:354:.88);
\draw[->,refblue,very thick,dashed] (9.16,0) arc(0:352:.66);
\fill[ink] (9.38,0) circle (.04) node[right] {$1$};
\draw[->] (1.35,0) --node[above] {$w=z^2$} (2.63,0);
\draw[->] (5.63,0) --node[above] {$w^2$} (7.23,0);
\node at (0,-1.29) {$V^{\rm reg}$};
\node at (4.25,-1.29) {$V^{\rm reg}/C_\theta$};
\node at (8.5,-1.29) {$V^{\rm reg}/C$};
\end{tikzpicture}
\caption{A half-circle upstairs makes one turn in the stabilizer
quotient and two in the full quotient. The two turns on the right
are drawn at different radii for visibility.}
\label{fig:meridian}
\end{figure}

\end{example}

\section{A reduction using equal arcs}\label{sec:subdivision}

Let $\mathbf b\phi$ be non-extendable of positive angle $\gamma$.
We obtain a short relative position without changing the inducing
complex, even when $k/d$ is large. The product description is
that of \cite[Proposition~7.17]{DM}. We choose the subdivision
so that the chamber hypothesis of \cite[Corollary~27.2]{BZ}
holds and identify the action on the rational Levi. In this
construction some power of the isogeny is a split Frobenius.

\begin{lemma}\label{lem:subdivision}
The covering complex for $\mathbf b\phi$, with both its group
actions, can be computed using a single simple ribbon $c$ in a
product of copies of $G$. In the product write $\delta$ for the
diagram action and $I'$ for the initial face type. There is a
vector $v$ in the relatively open face of type $I'$ satisfying
\[
     (c\delta+(c\delta)^{-1})v=2\cos(\gamma/m)v ,
\]
where $m$ is the number of copies. The eigenspace of $c\delta$
for $\exp(i\gamma/m)$ is maximal with pointwise stabilizer
$W_{I'}$. Its relative group, with its action on the rational
Levi, identifies with the original $C$.
\end{lemma}
\begin{proof}
Use the angular representative of Section~\ref{sec:angles}.
Choose $m$ so that $0<\gamma/m<\pi$. A small change of the initial
point $x$ makes the $m+1$ division points admissible, since each
excluded condition on $V$ is a proper real hyperplane. Write
$\xi=\exp(i\gamma/m)$, and write $a_iC_0$ for the chamber at
$\xi^i x$. Take $a_0=1$, so $a_m=b$. Put
\[
 c_i=a_i^{-1}a_{i+1}\quad(0\le i<m),\qquad
 F'(g_0,\ldots,g_{m-1})=(g_1,\ldots,g_{m-1},F(g_0)).
\]
The arrow for each $c_i$ is simple. Put $c=(c_i)_i$ and
$I'=(I_{a_i})_{i<m}$. The map
\[
     y\longmapsto (\xi^i a_i^{-1}y)_{0\le i<m}
\]
identifies $V$ with the $\xi$-eigenspace of $c\delta$, by solving
the successive component equations. Take $v$ to be the real
part of the image of $x$. Each component belongs to its indicated
open face. The same component calculation for any tuple of Weyl
elements $(u_0,\ldots,u_{m-1})$ identifies its $\xi$-eigenspace
by the zeroth component with
$\ker(u_0\cdots u_{m-1}\phi-\xi^m)$. Since $\xi^m=\zeta$, this
proves maximality. Every element of $W_{I'}c\delta$ has this
same eigenspace, since it contains the displayed one and its
dimension cannot be larger. The projections onto the component spaces show
that the pointwise stabilizer is $W_{I'}$. A normalizing tuple must
act by the same transformation on $V$ in all the displayed
coordinates, and every normalizer $u$ of $V$ acts by the tuple
$(a_i^{-1}u a_i)_i$. This proves the claim about relative groups.

Finally the successive cosets in the cover are precisely the
components of one coset in the product group
\cite[Proposition~7.17]{DM}. Projection to component zero
identifies $(G^m)^{F'}$ with $\Gamma$ and the rational Levi with
$M$. In fact the Levi entries satisfy
$l_i=\dot c_i l_{i+1}\dot c_i^{-1}$, with $l_m=F(l_0)$.
On the torus the normalizing tuples act as above. On the simple
root subgroups the same assertion follows by transport of the
pinning, as in Proposition~\ref{prop:coeff-stabilizer}.
These identifications preserve both actions and the cohomological
grading. If $I=S$ the same assertions follow from the component
equations with the zero vector and the identity ribbon.
\end{proof}

\section{Concentration at a chamber face}\label{sec:coeff-small}

In this section we rename the product data of Lemma~\ref{lem:subdivision} as $G,F,I,c,\phi$ and write $\Gamma=G^F$. We use ordinary equivariant kernels on complete flags.  The two
Bruhat inequalities and their comparison with a chamber eigenvector
come from \cite[Lemmas~3.2.5 and~3.3.7]{Ete}.  We include the
argument in this category since it applies equally to a cyclic
permutation of factors with an isogeny at the last step.  In
particular the endomorphism inducing the diagram automorphism need
only have a split Frobenius power.

Let $\mathcal B=G/B$ have dimension $N$ and let
$K=\overline{\mathbb Q}_\ell$.  Ignore Tate twists in this section.
In $D_G^b(\mathcal B^2,K)$ take convolution
$A*B'=p_{13!}(p_{12}^*A\otimes p_{23}^*B')$ without a shift.
For the inclusion $j_w$ of the orbit of relative position $w$ write
\[
       \Delta_w=j_{w!}K[\ell(w)],\qquad
       \nabla_w=Rj_{w*}K[\ell(w)].
\]
We suppress the convolution sign.  These objects differ by a
common shift from the perverse normalization.  A filtration means
a finite succession of distinguished triangles.

\begin{lemma}\label{lem:coeff-flags}
The following assertions hold for $u,v\in W$.
\begin{enumerate}
\item The product $\Delta_u\Delta_v$ has a filtration by shifts
of $\Delta_t$ with $t\geq uv$.  The term for $uv$ occurs exactly
once, without a shift.
\item The product $\Delta_u\nabla_v$ has a filtration by
$\Delta_t[j]$ with $j\geq0$ and $t\leq uv$.  Again the term for
$uv$ occurs exactly once, without a shift.
\item The dual statements hold on exchanging standards and
costandards and negating the shifts.  Also $\nabla_{u^{-1}}$
is the convolution inverse of $\Delta_u$.
\end{enumerate}
\end{lemma}
\begin{proof}
For a simple reflection $s$, the two endpoints of a pair in the
closed rank-one correspondence lie in a common projective line.
The intermediate flag for $\Delta_s\Delta_s$ runs through an affine
line for equal endpoints, and through a punctured affine line for
distinct endpoints.  Hence its terms are $\Delta_1$ and shifts
of $\Delta_s$.  Here the shift of the diagonal term is zero by
$H_c^2(\mathbb A^1)=K(-1)$ and the shift $[2]$ in the two kernels.
The cone of $\Delta_s\to\nabla_s$ has terms $\Delta_1[1]$ and
$\Delta_1$ by the punctured normal line of the diagonal.
All these cohomology sheaves on single orbits are constant by
connectedness of the stabilizers.  For $\Delta_s\nabla_s$ the
equal endpoints still give $\Delta_1$.  At distinct endpoints
one obtains, up to shift, compact cohomology of $\mathbb A^1$
with the derived direct image from its complement of one point.
This vanishes by duality and the isomorphism from ordinary
cohomology of the affine line to that of a point.  Thus
$\Delta_s\nabla_s=\Delta_1$, and reversing the two endpoints
gives the other inverse.

Standard products at additive length are the standard for the
product, by the unique intermediate flag.  Consequently
$\Delta_u\Delta_s$ has the single term $\Delta_{us}$ at an
ascent and that term together with shifts of $\Delta_u$ at a
descent.  For $\Delta_u\nabla_s$ the descent gives just
$\Delta_{us}$ by cancellation.  At an ascent the extra terms are
$\Delta_u[1]$ and $\Delta_u$ by the cone just computed.
Write $v=sv'$ reduced.  Omitting $s$ compares $uv'$ with $uv$.
Since $v'^{-1}\alpha_s>0$, one has $uv'<uv$ if $u\alpha_s>0$
and $uv'>uv$ if $u\alpha_s<0$, by the reflection criterion for
Bruhat order.  Induction on $\ell(v)$ gives both assertions,
including uniqueness of the unshifted extremal term.

Finally Verdier duality followed by $[-2N]$ interchanges the two
kinds of kernels and commutes with convolution up to Tate twists.
For the latter assertion one can trivialize the middle flag
locally by a section of $G\to\mathcal B$.  Equivariance then
identifies the two factors with exterior factors on the two
remaining flag spaces, giving the common shift from the smooth
middle flag.  The projection to the endpoints is proper.
This proves the dual statements.
\end{proof}

Write $\mathcal T(A)=p_*f^*A$ in the equivariant category of the
coset $GF$ for the maps
\[
 p:\mathcal B\times GF\to GF,\qquad
 f:(P,gF)\longmapsto(P,gF(P)).
\]
We identify this category with the derived category of
$K\Gamma$-modules by the Lang equivalence.  The fibre at $F$
computes the complete-flag cohomology.  The morphism $p$ is
proper and $f$ is smooth of relative dimension $D=\dim G-N$.
Indeed the choice of $g$ carrying the given flag $F(P)$ to the
second flag is a torsor under a Borel subgroup.  Smoothness does
not require the differential of $F$ to vanish.
The left adjoint of $\mathcal T$ is
$\mathcal L=f_!p^*[2D]$ up to twist.

\begin{lemma}\label{lem:coeff-filt}
The complex $\mathcal L\mathcal T(A)$ has a filtration with terms
\[
      \Delta_x A\Delta_{\phi(x)^{-1}}[j],
       \qquad x\in W,\qquad j\geq0,
\]
allowing finite multiplicities.  For each $x$ the shift zero
comes from a one-dimensional top compact cohomology group.
\end{lemma}
\begin{proof}
Base change for $p$ gives pairs $P,Q$ of complete flags with a
common $gF$.  Put $P'=gF(P)$ and $Q'=gF(Q)$.  Stratify by the
position $x$ of $P,Q$.  The position of $Q',P'$ is
$\phi(x)^{-1}$.  For fixed flags with these two positions,
the choices of $g$ form a torsor under an intersection of two
Borel subgroups of dimension $D-\ell(x)$.  This group is smooth
and connected, with a torus and the common positive root groups.
The torsor description is locally trivial in the \'{e}tale topology
by choosing sections for the two orbit maps of $G$.  Its transition
maps are left and right translations in that connected stabilizer.
They act trivially on compact cohomology, and the same description
gives the constant equivariant cohomology sheaves.  The finite
truncation filtration therefore suffices, with no splitting
assumption on the equivariant derived direct image.

The coefficient is $A$ at $(Q,Q')$.  Projecting to $(P,P')$
after integration over this torsor gives the indicated convolution
by the projection formula.  A compact cohomology group of degree
$m$ contributes the shift $2D-m-2\ell(x)$, which is nonnegative.
The top group has dimension one by connectedness and smoothness.
\end{proof}

Suppose now that $c\in W$ carries $\phi(I)$ to $I$ as positive
simple roots, and put $\sigma=c\phi$.  On the real reflection space
use an invariant Euclidean product and unit simple roots, so diagram
automorphisms are orthogonal also for exceptional isogenies.
Suppose there is a point $v$ in the relatively open dominant face
of type $I$ and a complex unit $\zeta$ such that
\[
       (\sigma+\sigma^{-1})v=(\zeta+\zeta^{-1})v .
\]
Assume that the $\zeta$-eigenspaces of $a\sigma$, $a\in W_I$,
all equal $V$ and that the pointwise stabilizer of $V$ is $W_I$.
These are the properties of the chosen non-extendable rotation at
an angle at most $\pi$.

\begin{lemma}\label{lem:coeff-small-hom}
For $a,b\in W_I$ the complex
\[
 R\operatorname{Hom}_\Gamma\big(
     \mathcal T(\nabla_a\Delta_c),\mathcal T(\Delta_b\Delta_c)\big)
\]
has no negative cohomology.
\end{lemma}
\begin{proof}
By left adjunction and Lemma~\ref{lem:coeff-filt}, cancel the last
standard in the first variable by moving its convolution inverse
to the second.  It suffices to check the assertion for
\begin{equation}\label{eq:coeff-small-hom}
 R\operatorname{Hom}_G\big(
        \Delta_x\nabla_a\Delta_c,\Delta_b\Delta_c\nabla_{\phi(x)}\big)
\end{equation}
for each $x$.  In fact the extra shifts $[j]$ in the source shift
the resulting Hom by $[-j]$.

To test nonvanishing only, first filter $\nabla_a$ by shifted
standards with indices $a'\in W_I$.  The products $a'c$ and $bc$
are length additive.  With $u=a'c$, $u'=bc$, a nonzero term
requires
\[
                xu\leq u'\phi(x),\qquad
                \phi(x)u^{-1}\leq (u')^{-1}x .
\]
For the first inequality apply Lemma~\ref{lem:coeff-flags} to
the two sides of the Hom.  A map of any degree from $\Delta_y$
to $\Delta_z$ is zero unless $y\leq z$, by support and adjunction.
For the second inequality multiply both variables on the left by
$\nabla_{(u')^{-1}}$ and on the right by $\nabla_{u^{-1}}$.
The two products become $\nabla_{(u')^{-1}}\Delta_x$ and
$\nabla_{\phi(x)}\nabla_{u^{-1}}$.  Use the dual filtrations and
the reversed support inequality for maps between costandards.

Writing $A=a'\sigma$ and $B'=b\sigma$, the inequalities on the
two cosets read $xA\leq B'x$ and $xA^{-1}\leq (B')^{-1}x$.
For the second one apply $\phi^{-1}$ to the Weyl group
inequality before appending $\phi^{-1}$ on the right.
For a Bruhat step $y<s_\beta y$ with $\beta>0$ and
$y^{-1}\beta>0$ the quantity
\[
 \langle(y-s_\beta y)v,v\rangle
       =2\,\langle v,y^{-1}\beta\rangle\langle\beta,v\rangle/
                                      \langle\beta,\beta\rangle
\]
is nonnegative.  The two sums of these quantities along the
inequalities add to zero, since $\sigma$ normalizes $W_I$ and
both $(A+A^{-1})v$ and $(B'+(B')^{-1})v$ equal
$(\zeta+\zeta^{-1})v$.  Thus every step has value zero.
In each step either $\beta$ or $y^{-1}\beta$ belongs to the root
system of $I$.  Hence $W_I x\sigma W_I=W_I\sigma xW_I$.
In particular, $x\sigma=i\sigma xj$ for some $i,j\in W_I$.
Now $x(\sigma j^{-1})x^{-1}=i\sigma$, and both elements
$\sigma j^{-1},i\sigma$ belong to $W_I\sigma$. Their common
$\zeta$-eigenspace forces $xV=V$, so $x$ normalizes
$W_I$.  Write $x=\alpha n$ with $\alpha\in W_I$ and $n$ the
positive-system representative.  The double-coset equality implies
$n\sigma=\sigma n$ because both sides preserve the positive system
of $I$.

We now return to \eqref{eq:coeff-small-hom} with its actual shifts.
Put $\beta=c\phi(\alpha)c^{-1}\in W_I$.  Moving normalized Levi
generators past the ribbons by the length-additive braid relations
gives the two arguments
\[
  \Delta_\alpha\nabla_{nan^{-1}}\Delta_n\Delta_c,\qquad
  \Delta_b\nabla_\beta\Delta_c\nabla_{\phi(n)}.
\]
Filter the first mixed pair by standards with shifts $\geq0$,
and the second by costandards with shifts $\leq0$. For the
second assertion apply the dual of Lemma~\ref{lem:coeff-flags}(ii)
to $\nabla_{\beta^{-1}}\Delta_{b^{-1}}$, then exchange the
two flags. This reverses convolution order and inverts the
indices.
Both operations preserve the required lower bound on Hom degrees.
For $y,z\in W_I$ we are left with
\[
 R\operatorname{Hom}_G(\Delta_y\Delta_n\Delta_c,
                         \nabla_z\Delta_c\nabla_{\phi(n)}).
\]
Multiply on the left by $\Delta_{z^{-1}}$.  The product
$\Delta_{z^{-1}}\Delta_y$ has indices $t\in W_I$ with
$t\geq z^{-1}y$.  Since $tn$ has additive length, the remaining
source has standard indices at least $tnc$, whereas the target has
indices at most $c\phi(n)=nc$.  The element $nc$ carries the
positive simple system on $\phi(I)$ to that on $I$, and hence
$\ell(tnc)=\ell(t)+\ell(nc)$.  The support inequality forces
$t=1$, $y=z$, and equality of the final indices to $nc$.
Every extremal term has shift zero.  The only Hom left is the
self-Hom of $\Delta_{nc}$, which is the equivariant cohomology of
its orbit and lies in nonnegative degrees.
\end{proof}

Let $F_I=\operatorname{Ad}(\dot c)F|_{L_I}$,
$M=L_I^{F_I}$ and $Y=\widetilde X(I,c\phi)$.  For a kernel $E$
on the two flag varieties of the Levi, write $\iota E$ for its
induction to pairs of complete flags in a common parabolic of
type $I$, extended by zero.  Explicitly the support space is
$G\times^{P_I}(\mathcal B_{L_I}\times\mathcal B_{L_I})$, with the
action of $P_I$ through its Levi quotient.  There is no shift.
This operation carries standards and costandards to the corresponding
kernels in $G$, by local trivialization over $G/P_I$ and the closed
embedding of the support space.  Write $\mathcal T_I$ for the
complete-flag functor for $F_I$ on the Levi.

\begin{lemma}\label{lem:coeff-small-trans}
There is a natural isomorphism
\[
 \mathcal T((\iota E)\Delta_c)
   \simeq R\Gamma_c(Y,K)[\ell(c)]\otimes_{KM}\mathcal T_I(E),
\]
with right action on the cover cohomology by inverse pullback.
\end{lemma}
\begin{proof}
On the graph of $F$, the three complete flags are $P,Q,F(P)$.
The first two refine a common parabolic $P_0$ of type $I$,
and $Q,F(P)$ have position $c$.  Since $c$ carries $\phi(I)$
to $I$ and is of minimal double-coset length, the partial flags
$P_0,F(P_0)$ have position $c$ and the final complete flag
determines $Q$ uniquely.  Pull back along the torsor of lifts
$gU_I\in Y$ of $P_0$.  Write $P$ in this frame as the refinement
given by a Borel subgroup $D_0$ of the standard Levi.  The refinement
$Q$ in the same frame is given by $F_I(D_0)$, because
$g^{-1}F(g)\in U_I\dot c F(U_I)$.  These identifications are
algebraic by the induced isomorphism of the flag varieties of
the common Levi for parabolics in position $c$.
The coefficient becomes the pullback of $E$ along
$D_0\mapsto(D_0,F_I(D_0))$.  The only shift is $[\ell(c)]$
from the standard kernel.  Taking the contracted product over
$M$ and applying K\"unneth and averaging proves the assertion.
\end{proof}

\subsection{Retaining the coefficient on one side}\label{sec:flag-filtration}

Compare \cite[Corollary~27.2(ii)]{BZ}, where the second input
comes from a Borel cover. Here we take trivial torus coefficients
on complete flags and retain the prescribed local system on the
first input. We give the geometric identification of the terms,
including their shifts, to use the filtration for a dimension
bound and its equality case. This also avoids an independence
assertion for the choice of parabolic in the cyclic product.

Write $L=L_I$, $\mathcal P=G/P_I$, $D_I=\dim(B\cap L)$.
For a left $KM$-module $X$ put
\[
 R X=R\Gamma_c(Y,K)[\ell(c)]\otimes_{KM}X .
\]
Let $\mathcal L_I$ denote the left adjoint to $\mathcal T_I$ in
the preceding notation. For $n$ preserving the positive system
of $I$ and commuting with $\sigma=c\phi$, let $X^{(n)}$ be
the representation on the same space as $X$ in which $m$ acts
by $X(\dot n^{-1}m\dot n)$. The possible $n$ are the canonical
representatives of $C=N_W(V)/W_I$.

\begin{theorem}\label{thm:one-flag}
Let $a\in W_I$ and let $X$ be a unipotent simple $KM$-module.
The complex
\[
 \operatorname{RHom}_\Gamma(R X,R\mathcal T_I(\Delta_a))
\]
admits a filtration with one term for each $n\in C$, given up
to Tate twist by
\begin{equation}\label{eq:flag-pieces}
 \operatorname{RHom}_M(X^{(n)},\mathcal T_I(\Delta_a)).
\end{equation}
\end{theorem}

\begin{proof}
We describe the filtration before taking Hom. The parabolic
space is
\[
 \mathcal S=\{(P_0,zF)\in\mathcal P\times GF:
                    \operatorname{pos}(P_0,zF(P_0))=c\}.
\]
It carries the equivariant local system $\mathcal X$ for $X$.
Take $P_0=hP_I$ and write
$h^{-1}zF(h)=p_1\dot c p_2$ with $p_1\in P_I$ and $p_2\in F(P_I)$.
The Levi coordinate is
$l=\bar p_1\dot c\,\bar p_2\dot c^{-1}$, bars denoting the two
Levi projections. It is well defined since the two projections
agree on the intersection after conjugation by $\dot c$. On
changing $h$ to $hp$ it becomes
$\bar p^{-1}l F_I(\bar p)$. Pull back the $F_I$-conjugation
equivariant sheaf on $L$ corresponding to $X$. Equivalently use
the torsor of solutions $u^{-1}lF_I(u)=1$, with right action of
$M$. Evaluation at $z=1$ shows that $R X$ is the compact direct
image in $z$ of $\mathcal X[\ell(c)]$.

By adjunction and Lemma~\ref{lem:coeff-small-trans} the complex
under consideration is
\[
 \operatorname{RHom}_G(\mathcal L R X,\Delta_a\Delta_c).
\]
Filter $\mathcal L R X$ by the relative position of
$A\in\mathcal B$ and $P_0$. This is the compact direct image to
$(A,zF(A))$ from triples $(A,P_0,zF)$ with $(P_0,zF)\in\mathcal S$,
with coefficient $\mathcal X[2D+\ell(c)]$. The indices are the
shortest representatives $n$ of the right cosets $W/W_I$. The
filtration exists by the closure order. Applying the derived
Hom reverses it.

\smallskip
\noindent\emph{Eliminating the other positions.}
It suffices here to test $X=\mathcal T_I(\Delta_b)$ for all
$b\in W_I$. Every unipotent simple occurs up to shift as a direct
summand of one such complex, by the toral definition and
semisimplicity. Each individual stratum functor preserves split
inclusions and projections. With this coefficient replace $P_0$
by a flag $A_0$ refining
it, with $(A_0,zF(A_0))$ in position $bc$. The compact direct
image in $A_0$ gives precisely the specified complex on
$\mathcal S$, since in the above coordinates it is the integral over
flags $B_0$ of $L$ in position $b$ with $lF_I(B_0)$, shifted by
$\ell(b)$. This is the proof of Lemma~\ref{lem:coeff-small-trans}
before integrating over $P_0$.

Filter further by $x=\operatorname{pos}(A,A_0)\in nW_I$. By
the calculation in Lemma~\ref{lem:coeff-filt} the terms are
shifts of
$\Delta_x\Delta_{bc}\Delta_{\phi(x)^{-1}}$.
For a nonzero Hom to a shift of $\Delta_{ac}$ the two inequalities
in the proof of Lemma~\ref{lem:coeff-small-hom} give
\[
      xb\sigma\le a\sigma x,\qquad
      x(b\sigma)^{-1}\le (a\sigma)^{-1}x .
\]
That proof gives $xV=V$. Its shortest representative $n$
therefore preserves $\Phi_I^+$ and commutes with $\sigma$.
This proves the vanishing outside the listed indices.

\smallskip
\noindent\emph{The normalizing positions.}
Fix such an $n$. We claim that the corresponding term of
$\mathcal L R X$ is
\begin{equation}\label{eq:upper-push}
  \Delta_n\,\iota(\mathcal L_I X)\,\Delta_c\,
                              \Delta_{\phi(n)^{-1}} .
\end{equation}
For $(A,P_0)$ of position $n$ there is a unique refinement $B_0$
of $P_0$ in position $n$ from $A$. In coordinates
$(A,P_0)=(\dot n^{-1}B,P_I)$, the refinements in the Levi cell
indexed by $y\in W_I$ have position $ny$ from $A$, since
$\ell(ny)=\ell(n)+\ell(y)$. The cell for $y=1$ is a point.
The refinement map is algebraic. In these coordinates the
stabilizer of the pair is
\[
 P_I\cap {}^{\dot n^{-1}}B
    =(B\cap L)\ltimes(U_I\cap{}^{\dot n^{-1}}U),
\]
where $U$ is the unipotent radical of $B$. This group fixes the
refinement $B$, so the required map is the projection from the
corresponding homogeneous space to $G/B$. The same refinement for
$(A',P_1)=(zF(A),zF(P_0))$ at $\phi(n)$ is $B_1=zF(B_0)$.
Transport $B_1$ back to $P_0$ at the minimal position $c$ as in
Lemma~\ref{lem:coeff-small-trans}, obtaining $B_2$. In the frame
$h$ at $P_0$ the relation is $B_2=lF_I(B_0)$ on Levi flags.

Fix $A,P_0,A',P_1$ and choose one solution $z_0$ locally in the
\'etale topology. Such a choice exists by smoothness of the orbit
map for the final pair. Every solution has the form $kz_0$, with
$k$ in the stabilizer of $(A',P_1)$. This stabilizer has dimension
$D-\ell(n)$ by the displayed intersection formula at $\phi(n)$.
Project to the Levi of $P_1$ and transport to $P_0$ using their
relative position $c$. The image is the full Borel subgroup of
$L$ fixing $B_2$, since before transport the projection is onto
the Borel fixing $B_1$. If $\bar k$ denotes the transported image,
the two Levi coordinates satisfy $l(kz_0)=\bar k l(z_0)$.
Thus all $l$ with $B_2=lF_I(B_0)$ occur. The kernel of the
projection is a product of root groups as a variety. The fibres
over $l$ are affine spaces of dimension $D-\ell(n)-D_I$.

The coefficient is pulled back from $l$. Integration over the
affine fibres gives only the top compact trace, leaving the shift
\[
  2D+\ell(c)-2\bigl(D-\ell(n)-D_I\bigr)
      =2D_I+2\ell(n)+\ell(c).
\]
Of this shift $[2D_I]$ enters the integral in $l$ defining
$\mathcal L_I X$. The rest belongs to the three standard kernels
for the steps $n,c,\phi(n)^{-1}$. Indeed the remaining flags
in order are $A,B_0,B_2,B_1,A'$. Conversely these flags in the
indicated positions recover $P_0$ and $P_1$ by projection, and
the unique-refinement property recovers the same constraints.
This identifies the two direct images in \eqref{eq:upper-push}.
Changes of frame act on $l$ by twisted conjugation and on the
coefficient by its given equivariance. The compact trace of an
affine fibre is invariant under every change of frame. Thus the
identification descends with its equivariant structure.

The first two factors of \eqref{eq:upper-push} are naturally
isomorphic to $\iota(\mathcal L_I(X^{(n)}))\Delta_n$. To see
the direction of the twist, take the standard pair of parabolics
$(P_I,{}^{\dot n}P_I)$ and use the frames $1,\dot n$. Matching
refinements at position $n$ takes a Levi flag $D_0$ in the second
frame to \({}^{\dot n}D_0\) in the first. Applying this to both flags
transports the inner kernel by $\operatorname{Ad}(\dot n)$.
This map commutes with $F_I$ by the pinning calculation in
Proposition~\ref{prop:coeff-stabilizer}. On the stabilizer at the
identity of the twisted conjugation space, transport takes $X$
to $m\mapsto X(\dot n^{-1}m\dot n)$. Equivariance gives the same
identification over the full orbit. Move the last factor in
\eqref{eq:upper-push} across the Hom. With
$A_L=\mathcal L_I(X^{(n)})$ and $B_L=\Delta_a$ in the Levi,
the resulting Hom is from
\[
  (\iota A_L)\Delta_n\Delta_c
       \quad\text{to}\quad
  (\iota B_L)\Delta_c\nabla_{\phi(n)} .
\]
Set $t=nc=c\phi(n)$, shortest in its $W_I,W_{\phi I}$ double
coset. Project both complete flags to the corresponding partial
flags. The source is extended by zero from the union of positions
$\ge t$ on partial flags, and the target vanishes outside
positions $\le t$. Indeed Bruhat projection is order preserving
and convolution on the left with an inner kernel preserves the
partial flags. We may restrict both arguments to partial position
$t$ by first restricting to the open union $\ge t$ and then using
adjunction to the closed inclusion of the stratum there.

On this partial stratum each of the two outer products restricts
to the restriction of $\Delta_t$. For the second product this
follows at once from the upper bound of Lemma~\ref{lem:coeff-flags}
and minimality of $t$. For the first, an extra position would be
$yt$ with $1\ne y\in W_I$. Convolve on the left by
$\Delta_{y^{-1}}$ and evaluate at $t$. All intermediate flags then
have position $yt$ to the last flag by length additivity. They
form an affine cell of dimension $\ell(y)$, so a nonzero
restriction at $yt$ would give a nonzero stalk at $t$ after
this convolution. Here the ordinary cohomology sheaves on the
flag orbit are constant by connectedness of its stabilizer, and
the affine cell has just one compact cohomology degree. But
$\Delta_{y^{-1}}\Delta_n=\Delta_{y^{-1}n}$, and its product with
$\Delta_c$ has lower bound $y^{-1}t>t$, a contradiction.
At $t$ itself the shifts agree by Lemma~\ref{lem:coeff-flags}.

Finally, over the standard partial pair
$(P_I,{}^{\dot t}P_{\phi I})$ the two refinement varieties
identify with $\mathcal B_L^2$, transporting the second to the
common Levi. The stabilizer is $L$ extended by the intersection
of the two unipotent radicals. This kernel acts trivially on the
refinements. Pullback of $L$-equivariant complexes to the
stabilizer is fully faithful. Indeed the classifying space of the
kernel has the cohomology of a point, by the simplicial resolution
whose terms are powers of a split unipotent group. Both restricted
complexes are such pullbacks. In the convolution with $\Delta_t$
the intermediate refinement is unique, so their kernels on
$\mathcal B_L^2$ are $A_L[\ell(t)]$ and $B_L[\ell(t)]$. The shifts
cancel. Equivariant descent to the fibre therefore identifies the
Hom with $\operatorname{RHom}_L(\mathcal L_I(X^{(n)}),\Delta_a)$,
which gives \eqref{eq:flag-pieces} by adjunction.
\end{proof}

\begin{corollary}\label{cor:coeff-upper}
Return to the original non-extendable ribbon of arbitrary positive angle. Write
$\mathcal V_\theta=\operatorname{Hom}_M(V_\theta,H_c^*(Y,K))$,
where $m$ acts by pullback under $y\mapsto ym$. For every
irreducible unipotent $\theta$, the groups
$\mathcal V_\theta^i$ are pairwise disjoint as $\Gamma$-modules and
\[
       \dim\operatorname{End}_\Gamma(\mathcal V_\theta)
                         \le |C_\theta|.
\]
If equality holds for this one $\theta$, every irreducible
$\Gamma$-constituent of $\mathcal V_\theta$ occurs, among the
unipotent coefficients, for precisely the orbit $C\theta$.
All these occurrences have identical graded multiplicities.
\end{corollary}
\begin{proof}
We can compute in the cyclic product of
Lemma~\ref{lem:subdivision}. In the tensor convention use
$X=V_\theta^\vee$. Indeed averaging identifies the tensor product
over $KM$ with the invariants in $H_c^*(Y)\otimes V_\theta^\vee$
for the left action by pullback on the first factor. The common
shift $[\ell(c)]$ has no effect on disjointness or on Hom between
two induced complexes. For a simple $\Gamma$-module $\rho$ put
$d_{\rho\theta}=\dim\operatorname{Hom}_\Gamma(\rho,\mathcal V_\theta)$,
summing over the degrees. Write $D_0=(d_{\rho\theta})_{\rho,\theta}$.
For each $a$ let $h_{\mu,a}$ be the total multiplicity of
$V_\mu^\vee$ in $\mathcal T_I(\Delta_a)$. All constituents of
that complex are unipotent, and for every $\mu$ some
$h_{\mu,a}>0$.

First retain the grading. Choose $a$ with $h_{\theta,a}>0$.
Let $j$ be the largest degree in which any $V_\mu^\vee$ with
$\mu\in C\theta$ occurs in $\mathcal T_I(\Delta_a)$, and choose
such a $\mu$ in degree $j$. The right side of the filtration
\eqref{eq:flag-pieces} has no cohomology above $j$. The same
holds for the filtered complex by the long exact sequences.
By semisimplicity this complex has as a direct summand
\[
  \operatorname{RHom}_\Gamma(R V_\theta^\vee,
                                   R V_\mu^\vee)[-j].
\]
The two arguments are isomorphic as complexes by
Lemma~\ref{lem:angular} and semisimplicity. If any $\rho$ occurred
in two different degrees of the first, its derived endomorphisms
would have positive cohomology, a contradiction.

By semisimplicity the sum of the cohomology
dimensions of a derived Hom of two finite complexes is the
ordinary inner product of their total multiplicity columns.
The filtration in Theorem~\ref{thm:one-flag} therefore gives
\[
 \sum_\mu (D_0^{\mathsf t}D_0)_{\theta\mu}h_{\mu,a}
       \le |C_\theta|\sum_{\mu\in C\theta}h_{\mu,a}.
\]
The columns indexed by $C\theta$ are identical even degree by
degree, by the transport of Lemma~\ref{lem:angular}, since a
path to each translate exists. The terms of the left side in
this orbit sum to
$\dim\operatorname{End}_\Gamma(\mathcal V_\theta)
 \sum_{\mu\in C\theta}h_{\mu,a}$. Choosing $a$ with
$h_{\theta,a}>0$ gives the bound. In case of equality, for
each $a$ the sum of the remaining terms is zero. Each is
nonnegative, so taking a detecting $a$ for each $\mu$ outside
the orbit proves the assertion. Finally all constituents of
$\mathcal V_\theta$ are unipotent by the same detection and
Lemma~\ref{lem:coeff-small-trans}, since the complete flag
complex for $ac$ has only unipotent constituents
\cite[\S2.1]{BDR}. The same fact, applied to the Levi,
justifies the assertion on the constituents of
$\mathcal T_I(\Delta_a)$ above.
\end{proof}

\begin{remark}[Disjointness from the covering filtration]\label{rem:cover-input}
There is a short way to isolate the disjointness assertion
from the input of \cite[Corollary~27.2(ii)]{BZ}. In its
one-step situation denote the induction functor by $R$, the
inner Weyl group by $W_{I'}$, and the complexes of the Levi
Borel covers by $V_a$ for $a\in W_{I'}$. Put
$T=\bigoplus_a V_a$. In characteristic zero the simple
$M$-module $X=V_{\theta^\vee}$ is projective. It occurs in
some $H^s(T)$, since already the trivial torus summands detect
each unipotent simple. Take the largest such $s=j$.
On summing the cited filtration over $a$, every normalizer
representative $w$ gives one copy of
$\operatorname{RHom}_M(X,T)$, because $a\mapsto w^{-1}aw$
permutes $W_{I'}$. Thus
$\operatorname{RHom}_\Gamma(RX,RT)$ has no cohomology
above $j$. Semisimplicity splits off $X[-j]$ in $T$.
Consequently
\[
 H^n\operatorname{RHom}_\Gamma(RX,RX)=0\qquad(n>0).
\]
Indeed the same complex shifted by $[-j]$ is a summand of the
preceding Hom complex. A common constituent of $H^s(RX)$
and $H^{s+n}(RX)$ would give a nonzero class in this group.
Lemma~\ref{lem:subdivision} supplies the one-step face and the
maximal eigenspace even for large angles, preserving both finite
groups and the complex. This deduction from the cited filtration
uses detection by individual cohomology groups. It requires no
spanning assertion for virtual characters. The one-sided
filtration above also keeps track of the stabilizer bound and
of the off-orbit terms when the bound is attained.
\end{remark}

\section{Traces with a unipotent coefficient}\label{sec:coeff-trace}

The scalar used to extend the coefficient across a diagram automorphism
enters the trace of a rotation.  We keep the extension in every trace
and compare it over two fields by restriction of central idempotents.
For the constant coefficient the divisibility, repetition and
congruence arguments are in \cite[Lemmas~88.2, 88.4 and
Propositions~88.3, 88.5]{BZ}. On a cover we must also compare a
character on a semidirect product. Two extensions differing by
a linear character $\lambda$ of the stabilizer give traces
differing by the factor $\lambda(v)^{-1}$ for a braid with
image $v$. Comparing their restrictions to the Levi alone would
lose this factor.

In this section $b$ denotes the positive ribbon $\mathbf b$.
In Weyl group actions we take its image, while in all gallery
and Hecke products we keep the entire braid.
Write $F_I=\operatorname{Ad}(\dot b)F|_{L_I}$, $M=L_I^{F_I}$,
$\Gamma=G^F$, $Y=\widetilde X(I,b\phi)$ and
$Z=(Z^\circ(L_I))^{F_I}$.  We use the notation $C=N_W(V)/W_I$.
An element $u$ of $B(C_\theta)$ has image $v$ in $C_\theta$.
Write $U_u$ for its pullback on $H_c^*(Y)$ and $S_m$ for pullback
by $y\mapsto ym$.  Thus
\[
 S_mS_n=S_{mn},\qquad U_uS_mU_u^{-1}=S_{{}^{v}m}.
\]
We use the identification of $B(C_\theta)$ with the inverse image of
$C_\theta$ in $B(C)$ and the action of $C$ on the Levi from the pinned
representatives.  The argument also applies to the cyclic subgroups
obtained by taking a transverse line at a reflecting hyperplane.
Take an extension $\widehat\theta$ to $M\rtimes C_\theta$.
Set
\[
 {\cal V}_{\theta}=\operatorname{Hom}_{M}(\theta,H_c^*(Y)),
 \qquad A_u(f)=U_u f\widehat\theta(1,v)^{-1}.
\]
Here the notation $\theta$ on the left also denotes its vector space.
With the convention of a right group algebra action by inverse pullback,
this uses the dual coefficient in tensor induction.  Duality preserves
the stabilizer and the two conventions give the same collection of
assertions.  In formulas with a character as argument of a trace we
use its representation, and elsewhere its character value.

For a degree-preserving operator $D$ put
$\operatorname{str}(D)=\sum_i(-1)^i\operatorname{Tr}(D|H^i)$,
with the graded space understood.  Put
\[
 s_{\theta,q}(u)=\operatorname{str}(A_u),\qquad
 P_{\theta,q}=s_{\theta,q}(1),\qquad
 t_{\theta,q}(u)=s_{\theta,q}(u)/P_{\theta,q}.
\]
The degree formula for Lusztig induction gives
\[
 P_{\theta,q}=\epsilon\,\frac{|\Gamma|_{p'}}{|M|_{p'}}\,\theta(1),
 \qquad \epsilon\in\{1,-1\}.
\]
We use the disjointness and upper bound in
Corollary~\ref{cor:coeff-upper}, in particular
$\dim\operatorname{End}_\Gamma{\cal V}_\theta\leq|C_\theta|$.
The projection onto invariants in
$H_c^*(Y)\otimes\theta^\vee$ gives
\begin{equation}\label{eq:coeff-projection}
 s_{\theta,q}(u)=\frac{1}{|M|}\sum_{m\in M}
 \operatorname{str}(S_mU_u)\,
 \widehat\theta\big((m,v)^{-1}\big).
\end{equation}
This order of the two factors follows by applying the projection
after the operation $U_u\otimes\widehat\theta^\vee(1,v)$.

\begin{lemma}\label{lem:coeff-divisibility}
The traces $\operatorname{str}(S_mU_u)$ belong to
$|\Gamma|\mathbb Z[1/p]$ and are independent of the cohomological
prime.  If $\mathcal O$ denotes the algebraic integers, then
\[
 \theta(1)t_{\theta,q}(u)\in |(1-v)Z|\,\mathcal O[1/p],
 \qquad (1-v)Z=\{z\,{}^vz^{-1}:z\in Z\}.
\]
\end{lemma}
\begin{proof}
We give the changes needed for the cover in
\cite[Lemma~88.2 and Proposition~88.3]{BZ}.
Choose a split power $\Phi$ of $F$ defining all lifts and maps in a
fixed expression for $u$.  The maps for positive cyclic moves on
the covers are finite universal homeomorphisms.  Indeed moving the
remaining flags, followed by sufficiently many complete circuits,
completes each move to a split Frobenius power
\cite[Definition~7.21 and Lemma~7.22]{DM}.  Finiteness follows from
properness of the composite, separatedness and finite fibres.
An inverse move on geometric points can therefore be written using
positive moves and inverse split Frobenius powers.  Write $D$ for the
map on points giving $S_mU_u$.  For some $a\geq0$, $\Phi^aD$ is a
proper morphism and all factors commute with $\Phi$.
Use the correspondence $(\Phi^aD,\operatorname{id})$ on
the whole cover and twist its first projection by $\Phi^{j-a}$.
The trace formula for sufficiently large Frobenius powers, in the form
of \cite[Theorem~2.3.2]{Varshavsky}, as in \cite[Lemma~88.2]{BZ}, gives
\begin{equation}\label{eq:coeff-large-power}
 \operatorname{str}\big(S_mU_u(\Phi^*)^j\big)
      =|\operatorname{Fix}(\Phi^jD)|\qquad(j\gg0).
\end{equation}
The left side is a sum of finitely many exponentials $c_i\alpha_i^j$
with distinct nonzero $\alpha_i$ and nonzero coefficients, by simultaneous
triangularization.  Its tail spans a finite-dimensional space of
sequences.  More explicitly, for $n$ exponentials the matrix of moments
$(s_{a+i+j})_{0\leq i,j<n}$ is invertible for every $a$, by the
Vandermonde determinant.  The recurrence from the tail is thus rational,
with nonzero constant coefficient.  Solving backwards proves rationality
at $j=0$.  Two such sequences agreeing on a tail agree everywhere by the
product recurrence.  This proves independence of the prime, including
the case of the zero sequence.

For a prime $\ell\ne p$ take a Sylow $\ell$-subgroup $P$ of
$\Gamma$. It acts freely on $Y$ since a point stabilizer in
$\Gamma$ is contained in a conjugate of the unipotent radical
of the first parabolic. The variety $Y$ is quasi-projective,
being finite over a locally closed flag gallery. Hence
$R\Gamma_c(Y,\mathbb Z_\ell)$ is perfect over $\mathbb Z_\ell P$
by \cite[Proposition~3.5]{DL} or
\cite[Corollary~3.4 and Theorem~3.5]{Rickard}.  The operators,
including inverses of moves, act in the integral derived category
by invariance of the \'{e}tale site under universal homeomorphisms.
On a bounded complex of finite projectives a chain endomorphism has
alternating trace in $|P|\mathbb Z_\ell=|\Gamma|\mathbb Z_\ell$.
Add complements and
extend it by zero in each degree.  On a free module the trace is
$|P|$ times the sum of the identity coefficients of the diagonal
entries.  The alternating trace is unchanged on passing to rational
cohomology.  Varying $\ell$ proves the first assertion.

Conjugation by $S_z$, for $z\in Z$, sends $S_mU_u$ to
$S_{mz\,{}^vz^{-1}}U_u$.  Conjugation by $(z,1)$ has the same effect
on $(m,v)$ in the semidirect product.  Both factors of every summand in
\eqref{eq:coeff-projection} are therefore constant on cosets of
$(1-v)Z$.  Divide the sum by $|\Gamma|$ and use
$|M|P_{\theta,q}/|\Gamma|=\epsilon\,|M|_p\theta(1)/|\Gamma|_p$.
\end{proof}

\subsection{Coprime descent}

We use the repeated gallery of \cite[Lemma~88.4]{BZ}.
Let $r\ne p$ run through sufficiently large primes congruent to $1$
modulo a common multiple of $d$, the orders of the diagram actions
and the finite order parts of all Frobenius maps on the chosen tori.
Indeed the group generated by $W$ and $q^{-1}F$ on the common real
cocharacter space has order dividing $\delta |W|$. Each normalized
Levi map is the restriction of a member of this group, also after
a change of marking or a return to one component. We may impose
further fixed congruences of this form. Put
\[
 b_r=b\phi(b)\cdots\phi^{r-1}(b),\quad
 \Gamma_r=G^{F^r},\quad M_r=L_I^{F_I^r},\quad
 Y_r=\widetilde X(I,b_r\phi^r).
\]
Take the product lift, so that $\operatorname{Ad}(\dot b_r)F^r=F_I^r$
on the Levi.  The element $b_r\phi^r$ satisfies
$(b_r\phi^r)^d=\Pi_I^{kr}\phi^{rd}$ and has
the same maximal eigenspace and pointwise stabilizer.  The ribbon
paths for $B(C)$ agree under repetition by
Lemma~\ref{lem:angular}. The cyclic group of order $r$ acts on
$M_r$ by $F_I$, commuting with $C$.

Fix a place $\mathfrak r$ above $r$ in the algebraic closure
of $\mathbb Q$ and a reduction into $\kappa=\overline{\mathbb F}_r$.
Until we introduce a second place, all congruences refer to
$\mathfrak r$. We recall the elementary form of coprime
correspondence needed here.
\begin{lemma}\label{lem:coeff-coprime}
Let $\sigma$ act on a finite group $H$ with $\sigma^r=1$ and
$r\nmid |H|$, and put $H_0=H^\sigma$.  Restricting coefficients to $H_0$
gives an algebra surjection
\[
 Z(\kappa H)^{\langle\sigma\rangle}\longrightarrow Z(\kappa H_0).
\]
It sends $\sigma$-stable primitive central idempotents of $\kappa H$
bijectively to the primitive central idempotents of $\kappa H_0$.
For the corresponding ordinary characters $\chi,\chi_0$ one has
\[
 \chi(1)^2\equiv\chi_0(1)^2,\qquad
 \frac{\chi(h)}{\chi(1)}\equiv\frac{\chi_0(h)}{\chi_0(1)}
 \quad(h\in H_0).
\]
\end{lemma}
\begin{proof}
For a fixed group element the nonfixed pairs in the coefficient
of a product come in orbits of size $r$, proving multiplicativity.
If two fixed elements are conjugate in $H$, the nonempty set of
conjugators has cardinality prime to $r$, hence contains a fixed one.
Thus the class sum of an $H$-class meeting $H_0$ maps to the class
sum of a single $H_0$-class.  This gives surjectivity.

The ordinary idempotents reduce to primitive central idempotents.
Indeed the identity coefficient $\chi(1)^2/|H|$ is a unit, since
$\chi(1)$ divides $|H|$.  The reduced idempotents are orthogonal and
their number is the dimension of the centre.  The same holds for
$H_0$.  The primitive idempotents of the invariant centre are orbit
sums, and the sums of length $r$ restrict to zero.  Each singleton has
nonzero image by its identity coefficient.  Surjectivity between these
products of copies of $\kappa$ now gives the bijection.  Comparing coefficients
at $1$ and $h^{-1}$, using $|H|\equiv|H_0|$, gives the formulas.
\end{proof}

\begin{proposition}\label{prop:coeff-lifts}
For every sufficiently large $r$ as above one can choose a unipotent
character $\theta_r$ of $M_r$ with stabilizer $C_\theta$ and an extension
$\widehat\theta_r$ to $M_r\rtimes C_\theta$ such that
\begin{equation}\label{eq:coeff-char-r}
 \frac{\widehat\theta_r(m,v)}{\theta_r(1)}
 \equiv \frac{\widehat\theta(m,v)}{\theta(1)}
 \qquad(m\in M,\ v\in C_\theta).
\end{equation}
For these choices one has, simultaneously for all $u\in B(C_\theta)$,
\begin{equation}\label{eq:coeff-trace-r}
 t_{\theta_r,q^r}(u)\equiv t_{\theta,q}(u).
\end{equation}
Both traces are integral at the chosen prime above $r$.
\end{proposition}
\begin{proof}
Orbit counting gives $|M_r|\equiv|M|$ and
$|\Gamma_r|\equiv|\Gamma|$.  We may therefore take $r$ prime to both
orders and to $|C|$.  Apply Lemma~\ref{lem:coeff-coprime} to $M_r$
with $\sigma=F_I$ and let $\theta_r$ correspond to $\theta$.
The correspondence commutes with $C$, so its stabilizer is $C_\theta$.

The following comparison of covering varieties refines the
fixed-point argument in \cite[Lemma~88.4 and Proposition~88.5]{BZ}.
In the repeated
gallery use consecutive segments $x_i$ of type $\phi^i(b)$, with
$x_{i+r}=F^r x_i$.  They consist of cosets modulo the indicated
unipotent radicals, and neighbouring segments share their endpoint.
On geometric points the operation
\[
            (\sigma x)_i=F^{-1}x_{i+1}
\]
has $r$th power the identity and its fixed set identifies with $Y$
by $x_i=F^ix_0$.  The operation intertwines right multiplication by
$m\in M_r$ with right multiplication by $F_I^{-1}(m)$.  In fact the
multiplier at the start of the next segment is
$\dot b^{-1}m\dot b$.  The operation commutes with the lifted cyclic
moves.  To see this, split $x_i=(y_i,z_i)$ at the translated initial
factor to be moved.  The new segment is $(z_i,y_{i+1})$ and
$y_r=F^r y_0$.  This also verifies the assertion on the fixed set,
where the last entry becomes $F y_0$.  Factorizations with lengths
adding are compatible since the intermediate cosets are unique
\cite[Lemma~7.11 and Definition~7.13]{DM}.  The argument applies to
inverse moves on geometric points as well.

For $m\in M$, choose a common split power $\Phi$ for both galleries
and all the maps being compared.  Formula~\eqref{eq:coeff-large-power}
on the two covers gives congruent integers for large $j$, by counting
orbits of $\sigma$ on the fixed points for the repeated gallery.
Take integral cohomology at the prime $r$, modulo torsion.  On these
free lattices $\Phi^*$ is invertible, so $j$ can also be taken
divisible by the orders of all its reductions on the two galleries.
The operators being traced preserve the lattices.  It follows that
\begin{equation}\label{eq:coeff-geometric-r}
   \operatorname{str}(S_mU_{u,r})\equiv
   \operatorname{str}(S_mU_u)\qquad(m\in M),
\end{equation}
where the index $r$ denotes the repeated gallery.  The same argument
on ordinary flags, with any fixed element acting on the left,
requires no periodicity when no braid operator is inserted.

We apply the last observation to prove unipotence of $\theta_r$.
For $w\in W_I$ let $R_w$ be the toral Deligne--Lusztig character of
$M$ with trivial torus coefficient.  Repeat this complete-flag
gallery $r$ times using $F_I$.  Its virtual character $R_{w,r}$
is the toral character of $M_r$ of type
$w\phi_I(w)\cdots\phi_I^{r-1}(w)$, with $\phi_I$ the diagram action
of $F_I$. This is \cite[Corollary~7.32 with empty
parabolic]{DM}. See also the toral calculation of
\cite[proof of Lemma~87.5]{BZ}.  It holds without an additivity
assumption on the repeated product.  In particular $R_{w,r}$ is
$F_I$-invariant by rotation of the segments, and
$R_{w,r}(m)\equiv R_w(m)$ for $m\in M$.  Taking the ordinary
character inner product in the form involving $m^{-1}$, the nonfixed
terms vanish modulo $r$.  Lemma~\ref{lem:coeff-coprime} gives
\[
 \langle R_{w,r},\theta_r\rangle
   \equiv \frac{\theta_r(1)}{\theta(1)}
          \langle R_w,\theta\rangle .
\]
Choose $w$ with nonzero right-hand inner product, and exclude the
prime divisors of that integer.  This proves the assertion.

We next match the extensions, since the required character values
in \eqref{eq:coeff-projection} are at $(m,v)^{-1}$.
Choose any extension of $\theta_r$ to $M_r\rtimes C_\theta$
as supplied by the extension result above.  All extensions are
obtained from one by tensoring with linear characters of $C_\theta$,
by Schur's lemma.  Their number is smaller than $r$, so each is fixed
by $F_I$ acting trivially on $C_\theta$.  Apply
Lemma~\ref{lem:coeff-coprime} to this semidirect product.  The
corresponding character on $M\rtimes C_\theta$ lies over $\theta$,
because multiplication by the central idempotent of $\theta_r$
fixes the original extended idempotent and restriction is multiplicative.
More precisely, write $\chi_0$ for the corresponding character
of the fixed semidirect product. Its restriction to $M$ is a
positive multiple of $\theta$ because $\theta$ is invariant.
Applying the squared-degree congruence first to the semidirect
products and then to the normal subgroups gives
\[
       \chi_0(1)^2\equiv\theta_r(1)^2\equiv\theta(1)^2 .
\]
Both outer terms are bounded independently of $r$, so they agree
as integers for large $r$. Hence $\chi_0$ extends $\theta$.
Write $\widehat\theta=\chi_0\otimes\lambda$ for a linear character
of $C_\theta$. Twist the chosen extension upstairs by the same
$\lambda$. Its normalized values at $(m,v)$ are multiplied by
exactly $\lambda(v)$, which gives \eqref{eq:coeff-char-r} for all
$m,v$ simultaneously.

The shift $\sigma$ on the repeated gallery induces $F_I^{-1}$
on the multipliers. Its orbits there and its fixed points agree
with those for $F_I$.
The trace $\operatorname{str}(S_mU_{u,r})$ is constant on $F_I$-orbits
in $M_r$.  This follows from the same shift $\sigma$, which is an
isomorphism on the perfection and commutes with lifted moves.
Equivalently one may compare the fixed point counts for large powers
and use the backwards recurrence.  The other factor in
\eqref{eq:coeff-projection} is also invariant.  Thus only the
terms with $m\in M$ contribute modulo $r$, and
\eqref{eq:coeff-geometric-r} and \eqref{eq:coeff-char-r} give
\[
 \frac{s_{\theta_r,q^r}(u)}{\theta_r(1)}
   \equiv \frac{s_{\theta,q}(u)}{\theta(1)} .
\]
Here $|M_r|\equiv|M|$ allows cancellation of the averaging
denominators. Every operation is integral at $\mathfrak r$ since
the character degrees divide the respective group orders and
the geometric traces lie in $\mathbb Z[1/p]$. At $u=1$ the
degree formula gives units on both sides. Dividing by these
values gives \eqref{eq:coeff-trace-r}. The choice of extension
was made before fixing a braid. All auxiliary choices in the
fixed-point calculation can be made separately for each braid at
this same $r$.
\end{proof}

\subsection{Separation by the connected centre}

Write $Z_r=(Z^\circ(L_I))^{F_I^r}$. In this subsection it is
important to distinguish $q^{-1}F$ and $q^{-1}F_I$ on the real
cocharacter space of $T$. On the root span the first is
conjugate, by rescaling the factors, to the diagram action on
unit roots. Indeed on each irreducible factor $q^{-1}F$
intertwines the simple reflections and preserves the chosen
positive chamber, so after choosing invariant scalar products
its restriction is a positive scalar times the corresponding
isometry. On each cycle of factors the product of the scalars
is one, by finite order. Rescaling the scalar products therefore
gives the claimed realization, also for exceptional isogenies.
After the same rescaling $q^{-1}F_I=b(q^{-1}F)$ is represented
by $g=b\phi$, which preserves the positive system of $I$.
For a fixed positive integer $a$ put
\[
 y_0=q^{1/a}>1,\qquad
 \eta=\exp(2\pi i k/(ad)),\qquad
 y_r=y_0^r .
\]
\begin{lemma}\label{lem:coeff-special}
In any number field containing $y_0,\eta$, outside any prescribed
finite set of prime ideals, for every sufficiently large admissible
$r$ there is a prime ideal $\mathfrak l$ such that
\[
 y_r\equiv\eta\pmod{\mathfrak l},\qquad
 t_{\theta_r,q^r}(u)\equiv0\pmod{\mathfrak l}
       \quad(v\ne1).
\]
The last congruence holds at every prolongation, and all the normalized
traces are integral there.
\end{lemma}
\begin{proof}
We give the prime selection argument of \cite[Lemma~88.6]{BZ} and
check the extra degree in Lemma~\ref{lem:coeff-divisibility}.
The absolute norms of $y_0^r-\eta$ tend to infinity since every
conjugate of $y_0$ has absolute value $y_0>1$.  At any fixed prime
away from $p$ the valuations remain bounded.  Indeed this difference
divides $y_0^{adr}-1$, and for a prime $r$ exceeding both the residue
characteristic and the order of $y_0^{ad}$ in the residue field,
the latter difference can be divisible only when $y_0^{ad}$
reduces to $1$.  The geometric sum then reduces to $r$.
No prime above $p$ divides $y_0^r-\eta$.  Consequently we may avoid
any fixed finite set of primes.

Write $g=q^{-1}F_I$ on the real cocharacter space of the connected
centre. The equations given by vanishing of the roots in $I$
identify $X_*(Z^\circ(L_I))\otimes\mathbb C$ with
$(X_*(T)\otimes\mathbb C)^{W_I}$. In cocharacter coordinates
$g$ is integral away from $p$, since $F_I$ acts integrally and
$q$ is a unit there. The finite order part at $q^r$ is still $g$.
The group $C$
acts faithfully on the complex conjugate of $V$, contained in
$\ker(g-\zeta^{-1})$.  For each $v\ne1$ choose an integral vector
over a number field in this kernel on which $v-1$ is nonzero.
Enlarge the field temporarily and exclude the finitely many primes
at which one of these differences vanishes.  Reducing at a prime
dividing $y_0^r-\eta$ now supplies a vector in the kernel of
$q^rg-1$ moved by $v$.  Evaluation of cocharacters on a primitive
$l$th root of unity, where $l$ is the residue characteristic,
identifies this kernel with the scalar extension of $Z_r[l]$.
Thus $l$ divides $|(1-v)Z_r|$ for each $v\ne1$.

To show that $\theta_r(1)$ is an $l$-unit, put
$H_0=L_I/Z(L_I)$, and let $g_I=q^{-1}F_I$ on the cocharacter
space of its pinned torus. For every $w\in W_I$ we have
$\det(\zeta w g_I-1)\ne0$. Indeed the matrices are real, so
a $\zeta^{-1}$-eigenvalue would also give a $\zeta$-eigenvalue,
contrary to \cite[Theorem~8.3(iii) and Lemma~8.6]{DM}.
Exclude the finitely many prime divisors of these determinants
and their denominators. If $l$ divided $|H_0^{F_I^r}|$ there
would be a rational semisimple element $s$ of order $l\ne p$.
It lies in the centre of $C_{H_0}(s)^\circ$, since a maximal
torus containing it is connected. An $F_I^r$-stable maximal
torus of this connected centralizer contains $s$ and is
maximal in $H_0$. Such a torus exists by Lang's theorem.
Its rational order is $|\det(q^r w g_I-1)|$ for some $w\in W_I$,
by the isogeny $F_I^r-1$ on the torus. This order is prime to
$l$ since $q^r\equiv\zeta$ and $g_I^r=g_I$, a contradiction.
Now $M_r/Z(L_I)^{F_I^r}$ embeds in $H_0^{F_I^r}$ and
$\theta_r$ is trivial on the indicated centre. Hence its
degree divides $|H_0^{F_I^r}|$.
Lemma~\ref{lem:coeff-divisibility} proves
the assertion.  Contracting the selected prime to the original
number field preserves the assertions about the rational integers
and the congruence $y_r\equiv\eta$.
\end{proof}

\begin{corollary}\label{cor:coeff-large}
Choose any lifts $u_v\in B(C_\theta)$ for $v\in C_\theta$.
For every sufficiently large admissible $r$, their operators form a
basis of $\operatorname{End}_{\Gamma_r}{\cal V}_{\theta_r}$.
In particular the equality case of Corollary~\ref{cor:coeff-upper}
holds for $\theta_r$.
\end{corollary}
\begin{proof}
This is the analogue of \cite[Proposition~88.9]{BZ} for the
coefficient stabilizer. Lemma~\ref{lem:coeff-special} gives
\[
  (t_{\theta_r,q^r}(u_vu_w^{-1}))_{v,w\in C_\theta}
                       \equiv 1_{|C_\theta|}\pmod{\mathfrak l}.
\]
Write $B$ for this matrix before reduction.
The invertibility of $B$ gives linear independence by multiplying a
relation on the right by the inverse operators and taking traces.
The upper bound in Corollary~\ref{cor:coeff-upper} gives equality.
The same argument works for every unipotent coefficient at the
larger field independently.  Indeed Lemma~\ref{lem:coeff-special}
only uses the extension and divisibility by the order of the
adjoint group.  Its exceptional primes are independent of the
choice of that coefficient.
\end{proof}

\section{The polynomial of a rotation}\label{sec:coeff-rotation}

\subsection{The Frobenius power on the multiplicity space}

For a unipotent character $\chi$ let $a_\chi,A_\chi$ denote
the valuation and degree of its generic degree.  Write
$c_\chi=2N-a_\chi-A_\chi$, using the number $N$ of positive roots
of its own group.  We use the same notation for ordinary Hecke
labels. On an orbit of $s$ simple factors, substitute $x^s$
in the generic degree of the return group and take the product
of these polynomials over the orbits. Thus $N,a,A$ all acquire
the same factor $s$ on one orbit
\cite[\S3.3.23 and proof of Proposition~3.3.27]{DMR}.
On the simple module with label $E$ of the ordinary
equal-parameter Hecke algebra, the full twist acts by $x^{c_E}$
at parameter $x$.  Moreover
$\langle R_{\widetilde E},\chi\rangle\ne0$ implies $c_E=c_\chi$.
These are the full-twist scalar and the family identity used in
\cite[Lemma~9.3 and Proposition~9.4]{DM}.  Here $R_{\widetilde E}$
is the almost character paired contragrediently with a finite-order
extension of a stable Weyl group character to the diagram coset.
More precisely our convention is
\[
 R_{\widetilde E}=\frac1{|W|}\sum_{w\in W}
      \operatorname{Tr}((w\phi)^{-1}\mid\widetilde E)R_w .
\]
We make the same choice for the Levi. This way, multiplying the
diagram operator by a root of unity multiplies the almost character
by the reciprocal root, which cancels the change in the Hecke trace.

\begin{lemma}\label{lem:coeff-frobenius}
Assume equality in Corollary~\ref{cor:coeff-upper} for $\theta$,
and let $\rho$ occur in $\mathcal V_\theta$.  There is a sufficiently
divisible $n>0$ such that the eigenvalues of $(F^n)^*$ on
$\operatorname{Hom}_\Gamma(\rho,{\cal V}_\theta)$ all equal
\[
                         q^{\,nk(c_\rho-c_\theta)/d}.
\]
The integer $n$ may be replaced by any multiple.  In the repeated
gallery use $F^r$, $q^r$ and $kr$ in place of $F$, $q$ and $k$.
\end{lemma}
\begin{proof}
We compare complete flags with the multiplicity space. The
polynomial comparison below extends the calculation of
\cite[Lemma~12.1]{ZConcentration} to these periodic data. Here
we also need the eigenvalues on an individual coefficient space.
Choose $n$ such that $F^n$
and $F_I^n$ are the same split power on the Levi, all lifts and
morphisms are defined over this field, and the ordinary Frobenius
phases of the two groups in \cite[Corollary~7.31]{DM} have been
killed.  This is possible by periodicity and finiteness of the group
of Tits lifts. For each member of the finite orbit $C\theta$ fix
a path realizing the transport from $\theta$. Enlarge $n$ once
for the finitely many moves, inverse moves and lifts in these
paths. The coefficient representations carry the identity action
of the split power. All the chosen cyclic identifications
therefore commute with it.

For a complete-flag braid $z$ denote by $P^G_{\rho,z}(x)$ the
coefficient of $\rho^\vee$ in
\[
  \sum_E R_{\widetilde E}\,
            \operatorname{Tr}(T_z\phi\mid\widetilde E_x).
\]
The dual appears because pullback by $g$ represents the group
element $g^{-1}$ on cohomology.  The sum is over the stable labels
with extensions of finite diagram order and their deformations.
By \cite[Corollary~7.31]{DM}, at $x=q^{nj}$ for all sufficiently
large $j$ this is the alternating trace of $(F^{nj})^*$ on the
$\rho$-multiplicity space.  Indeed one applies the large-power trace
formula to each group element and extracts its character coefficient.
Here the convention on the constants $R_{\widetilde E}$ can
also be checked without a choice of real extensions. The
Hecke traces are polynomials in $x^{1/2}$, as recalled before
\cite[Proposition~7.30]{DM}. Evaluated on $x=q^{nj}$ they
are sums of exponentials in $j$. So are the actual power traces,
with nonzero bases. An identity for all large $j$ continues
to $j=0$ by the Vandermonde determinant. The resulting class
functions for $z=\underline w$ are the toral characters $R_w$,
which are self-dual as virtual characters. Orthogonality on
the diagram coset determines the constants uniquely, giving
the inverse inside the trace in our convention. In particular
$x=1$ gives the Euler multiplicity. Write $P^I_{\mu,h}$ for the coefficient of $\mu$ in the
analogous class function. It gives the multiplicity of $\mu^\vee$
in the ordinary inner cohomology,
using $\phi_I=\operatorname{Ad}(b)\phi|_{W_I}$ and $h\in W_I$.
This dual is required by our convention of right pullback on the
cover.  All degree invariants are unchanged by duality.
Let $m_{\rho\mu}$ be the signed multiplicity of $\rho$ in
$\mathcal V_\mu$.  Transitivity
\cite[Proposition~7.19(ii) and Corollary~7.20]{DM} gives
\begin{align}
 P^G_{\rho,hb}(q^{nj})
 &=\sum_\mu
 \operatorname{str}\big((F^{nj})^*
       \mid\operatorname{Hom}_\Gamma(\rho,{\cal V}_\mu)\big)
                       P^I_{\mu,h}(q^{nj}),\label{eq:coeff-trans}\\
 P^G_{\rho,hb}(1)&=\sum_\mu m_{\rho\mu}P^I_{\mu,h}(1).
 \label{eq:coeff-euler}
\end{align}
Indeed the contracted product is defined over this common field,
and the sum is over unipotent characters since the inner variety
has complete flags with trivial torus coefficient
\cite[Proposition~3.3.10(i)]{DMR}.

We justify the polynomial identity
\begin{equation}\label{eq:coeff-polynomial}
 P^G_{\rho,hb}(x)
   =\sum_\mu m_{\rho\mu}
                x^{k(c_\rho-c_\mu)/d}P^I_{\mu,h}(x).
\end{equation}
Use a common fractional power of $x$ specializing to $1$ at $x=1$.
In a deformed ambient simple module put $B=T_b\phi$.
It intertwines the inner Hecke algebra with its transform by
$\phi_I$, since the ribbon relation gives $BT_s=T_{\phi_I(s)}B$
for $s\in I$.  Only the stable inner labels $U$ contribute to the
trace of $T_h B$.  On their isotypic spaces $B$ is the tensor
product of the chosen diagram operator on $U_x$ and an operator
$B_{EU}$ on its multiplicity space.  Choose $D$ divisible by $d$
and both diagram orders, including the orders on the chosen
extensions. The identity $(b\phi)^d=\Pi_I^k\phi^d$ gives
\[
   B^D=T_{\underline{w_0}}^{2kD/d}\,T_{\underline{w_I}}^{-2kD/d}.
\]
Indeed $\phi^d$ preserves $I$ and fixes both full twists. On
the $U$-isotypic summand the two factors act by the ambient and
inner full-twist scalars. The diagram operator on $U_x$ has
$D$th power one. Thus
\[
  B_{EU}^{D}=x^{(kD/d)(c_E-c_U)}\,1,\qquad
  \operatorname{Tr}(B_{EU})=
                   b_{EU}x^{k(c_E-c_U)/d}
\]
for constants $b_{EU}$, since the normalized operator has finite
order.  Indeed we can perform this calculation over the field of
rational functions in a common fractional power of $x$.
The normalized operator has eigenvalues among the $D$th
roots of unity, so its trace is constant there. For any
label $E$ contributing to $\rho^\vee$ we can replace
$c_E$ by $c_\rho$.  Compare the resulting expression for
$P^G_{\rho,hb}(1)$ with \eqref{eq:coeff-euler} for every $h$.
The functions $h\mapsto\operatorname{Tr}(h\phi_I\mid\widetilde U)$
are linearly independent by coset orthogonality.  Consequently the
constant coefficient attached to each such $U$ is
$\sum_\mu m_{\rho\mu}\langle R_{\widetilde U},\mu\rangle$,
with the character inner product linear in its first argument.
Each nonzero inner product has $c_U=c_\mu$.  Multiplying back by
the monomials proves \eqref{eq:coeff-polynomial}.  This comparison
specializes only characters and requires no specialization of a
multiplicity-space basis.

By the equality case of Corollary~\ref{cor:coeff-upper}, the local labels
occurring in \eqref{eq:coeff-trans} form the single $C$-orbit
$\mathcal O$ of $\theta$, and $m_{\rho\mu}=m_{\rho\theta}\ne0$
on it. The previously chosen transports identify the relative
traces, since the common split power commutes with all of them.
The numbers $c_\mu$ agree as well. For some $h$ one has
\[
                  \sum_{\mu\in\mathcal O}P^I_{\mu,h}(1)\ne0.
\]
Indeed otherwise the projection of $\sum_{\mu\in\mathcal O}\mu$
onto the span of the toral characters with trivial coefficient
would vanish. This projection preserves the degree by
\cite[(1.31) and Proposition~1.36]{BMM},
\cite[\S3.3.23]{DMR} and the return-map argument of
Section~\ref{sec:products}. The sum has strictly positive degree.
For this $h$ the sum of the inner trace polynomials is nonzero
at $q^{nj}$ for all sufficiently large $j$.  Cancel it between
\eqref{eq:coeff-trans} and \eqref{eq:coeff-polynomial} to obtain
\[
 \operatorname{str}\big((F^{nj})^*
       \mid\operatorname{Hom}_\Gamma(\rho,{\cal V}_\theta)\big)
     = m_{\rho\theta}q^{njk(c_\rho-c_\theta)/d}.
\]
Only one cohomological degree occurs.  The nonzero eigenvalues are
therefore determined with their multiplicities by these power sums,
by the Vandermonde determinant.  This proves the lemma.
\end{proof}

\subsection{A transverse line}

The local argument in \cite[Lemma~87.2 and
Proposition~88.10]{BZ} concerns the constant coefficient.
For a prescribed coefficient the local order and the action on
the multiplicity space both enter. Let $H$ be a reflecting
hyperplane in $V$.  Write $C_H$ for its pointwise stabilizer in $C$
and put $e=|C_H\cap C_\theta|$, with $e>1$.  The local model of
Lemma~\ref{lem:local-meridian} has a larger standard Levi $L_J$ containing
$L_I$, with $W_J$ the pointwise stabilizer of $H$ in $W$.
In the coordinates used there $b=b_1 b_0$ with $b_0$ a ribbon
from $J$ to $\phi J$ and $b_1$ a non-extendable rotation in $W_J$
for $F_J=\operatorname{Ad}(\dot b_0)F$.  Its maximal eigenspace
in the span of $J$ is a line.  Its relative group is $C_H$, and
its coefficient group is $M$, since
$\operatorname{Ad}(\dot b_1)F_J=F_I$ on $L_I$.
These identifications transport $\theta$ and its extension along
the path used to reach the local model.  In particular a change
of coordinates conjugates the action on the Levi by the lifted
ribbon.  This is valid on the covers by \cite[Lemma~7.22]{DM}.

Let $M_J=L_J^{F_J}$, let $Y_0$ be the outer cover for $b_0$, and
let $Y_1$ be the inner cover for $b_1$.  By
\cite[Propositions~7.19 and~7.24]{DM}, the cover is
$Y_0\times^{M_J}Y_1$ and the local cyclic moves act on its
second factor.  Hence with right action on the first cohomology
factor by inverse pullback, the meridian acts as $1\otimes T$ on
\[
 H_c^*(Y_0)\otimes_{K M_J}
        \operatorname{Hom}_{M}(\theta,H_c^*(Y_1)),\qquad
 K=\overline{\mathbb Q}_\ell .
\]
Here $T$ uses the restriction of $\widehat\theta$ to
$M\rtimes(C_H\cap C_\theta)$.  A positive meridian in the
coefficient quotient rotates the line by $2\pi/e$, the
$|C_H|/e$ power of the ordinary local meridian.  Each simple
$K M_J$-module $U$ satisfies
\[
 \sum_i(-1)^i\dim\big(H_c^i(Y_0)\otimes_{K M_J} U\big)
    =\pm\frac{|\Gamma|_{p'}}{|M_J|_{p'}}\,\dim U\ne0
\]
by the induction degree formula \eqref{eq:degree-ind}.
In particular no nonzero simple $M_J$-summand is lost. Write
the inner coefficient space as $\bigoplus_U U\otimes E_U$.
Then $T$ acts as $1_U\otimes T_U$ on each summand, and $1\otimes T$
has the same blocks with each nonzero $U$ replaced by
$H_c^*(Y_0)\otimes_{K M_J}U\ne0$. Taking the least common multiple
of the minimal polynomials of the $T_U$ proves that $1\otimes T$
and $T$ have the same minimal polynomial.

For all admissible $r$ the same argument uses the repeated factors,
since $(b\phi)^r$ is the product of the $r$ translates of $b_1$
under the diagram of $F_J$ followed by $(b_0\phi)^r$.
The local lift of a coefficient is obtained by restriction of the
chosen extension on $M_r$.  The ribbon transporting coordinates
intertwines the two Levi Frobenius maps and hence their $r$th
powers.  Its conjugation action on the coefficient is the same
for all $r$. More explicitly, if the transporter has Weyl
label $h$ and product lift $\dot h$, the map
\[
     (m,v)\longmapsto
       (\dot h^{-1}m\dot h,h^{-1}vh)
\]
identifies the corresponding semidirect products, restricted
to the local subgroup. The conjugated lift and the pinned
representative for $h^{-1}vh$ give the same action by
Proposition~\ref{prop:coeff-stabilizer}. The map intertwines
the Levi Frobenius endomorphisms and hence their fixed points
for each power. Thus \eqref{eq:coeff-char-r} also holds for the local
semidirect products.  The proof of \eqref{eq:coeff-trace-r} applies
to their normalized traces.  No new choice of the extension is
necessary.

For example, in Example~\ref{ex:E7orders} a diagonal line has
$|C_H|=4$ and $e=2$. The rotation acting on the inner cover
has angle $\pi$. Pullback by a quarter turn alone would change
the coefficient, so it cannot supply the operator on this
multiplicity space. On a coordinate line $e=4$ and the quarter
turn does preserve the coefficient.

\begin{proposition}\label{prop:coeff-rank-one}
For a positive meridian of $B(C_\theta)$ at $H$, there are a root
of unity $\gamma_H$, a positive integer $a$, and integers
$m_{H,j}\geq0$ for $0\leq j<e$, such that the minimal polynomial
of its operator at $q$ is
\begin{equation}\label{eq:coeff-cyclo}
 \prod_{j=0}^{e-1}
 \left(Z-\gamma_H\,\exp(-2\pi i j/e)
             (y_0/\eta)^{m_{H,j}}\right).
\end{equation}
Here $y_0=q^{1/a}$ and $\eta=\exp(2\pi i k/(ad))$.
Infinitely many admissible primes $r$ split completely in the field
$\mathbb Q(y_0,\eta,\exp(2\pi i/e))$ and satisfy the same assertion
at $q^r$ with $y_r=y_0^r$ in place of $y_0$ and the same $\eta$.
The denominator and the primes can be chosen simultaneously
for all orbits.
\end{proposition}
\begin{proof}
Use the transverse line and temporarily let $\Gamma$ denote the
local ambient group.  Write $T_r$ for the local operator over the
extension field, $T_1=T$.  For large admissible $r$,
Corollary~\ref{cor:coeff-large} applied on the line says that
$1,T_r,\ldots,T_r^{e-1}$ span the endomorphism algebra.  It is
commutative and semisimple of dimension $e$.  The cohomology with
coefficient therefore has $e$ pairwise nonisomorphic simple
constituents of multiplicity one.  Each occurs in one degree,
and the corresponding eigenvalues of $T_r$ are distinct.

We compute the power of the meridian on the cover. Choose a
large multiple $L$ of $d$ and $e$ with
$2\pi/L<\min(\pi,2\pi k/d)$, and start at a phase for which
the subdivision points are admissible. In this paragraph
$F_J$ is the local Frobenius and $\psi$ its diagram action.
Write $A=kL/d$ and $B=L/e$. For successive simple labels
$z_i$ along this line one has
\[
              z_{i+A}=\psi(z_i),\qquad z_{i+B}=z_i .
\]
The first relation is periodicity of the marking. The second
uses the lift preserving $\Phi_I^+$ of the scalar rotation
through $2\pi/e$. For the repeated gallery, including $r=1$,
write the list of cosets on geometric points as an infinite
sequence $x_{i+rA}=F_J^r x_i$. A meridian shifts by $B$
places by Lemma~\ref{lem:angular}. This description also
covers $B>rA$, by successive prefix moves. Its Weyl image has
order $e$, so the coefficient operator disappears in every
$e$th power. Since $B e k r n=rA d n$,
\[
                  T_r^{ekrn}=\big((F_J^r)^{dn}\big)^* .
\]
This identity of pullbacks uses the chosen product lifts
throughout. It holds also at $r=1$, for $n$ divisible enough
to fix the coefficient and the chosen lifts.

For the eigenvalue calculation we now restrict to sufficiently
large admissible $r$, so that Corollary~\ref{cor:coeff-large}
supplies the equality required in Lemma~\ref{lem:coeff-frobenius}.
For such an $r$, take $n$ sufficiently divisible in that lemma
for the repeated gallery. On a constituent $\rho$ the eigenvalue
of the right side is $(q^r)^{nkr(c_\rho-c_{\theta_r})}$.
Thus every eigenvalue of $T_r$ there has the form
\begin{equation}\label{eq:coeff-monomial}
                     \xi\,(q^r)^{(c_\rho-c_{\theta_r})/e},
 \qquad \xi\ \text{a root of unity}.
\end{equation}
The exponents belong to a fixed finite set, since each $c$ is
that of an ordinary Weyl group label by degree preservation of
uniform projection and the family identity.  They are nonnegative.
In fact, at fixed $r$ the traces of sufficiently large powers of
a split Frobenius on each relative multiplicity space have bounded
denominators.  Project by character orthogonality for
$\Gamma_r\times M_r$ in the large-power trace formula on the
cover.  The resulting expression has algebraic integer numerator
and fixed denominator $|\Gamma_r|\,|M_r|$.  By the preceding lemma
and multiplicity one these traces, up to sign, are powers of a
single positive rational power of $q^r$.  A negative exponent
would give unbounded denominators at $p$.

The orders of the roots of unity in \eqref{eq:coeff-monomial} are
bounded independently of $r$.  To see this, let $K_r$ be the field
of values of the local extension of $\theta_r$.  Its degree is
bounded.  The Galois conjugates restrict to unipotent characters
because the toral characters with trivial coefficient have rational
values.  The number of unipotent characters is bounded by
$|W_I|^2$ by summing the squared norms of these toral characters,
each at most $|W_I|$ by toral orthogonality.  For each restriction
there are at most $e$ extensions.  By
Lemma~\ref{lem:coeff-divisibility} and \eqref{eq:coeff-projection}
every moment $\operatorname{str}(T_r^j)$ belongs to $K_r$.
Its expression as a sum of $e$ distinct exponentials has nonzero
coefficients, the signed dimensions of the constituents.  The
invertible matrix of the first $2e-1$ moments determines the monic
recurrence of degree $e$ using also the next moment.  Its coefficients
lie in $K_r$, so the eigenvalues have bounded degrees over
$\mathbb Q$.  The positive real powers in \eqref{eq:coeff-monomial}
have bounded degrees too, proving the assertion about roots of unity.

Choose $a$ clearing all the exponents, for all orbits.  Restrict to
primes splitting completely in the stated common number field,
and satisfying the initial congruences and $r\equiv1\bmod ad$.
For completeness, adjoin the appropriate roots of unity for
these congruences and take a finite Galois closure. Let $f$ be
the minimal polynomial of an integral primitive element of
this field. Infinitely many primes divide some nonzero value
of $f$. Indeed if the list were finite with product $P$, take
$n$ with $f(n)\ne0$. The nonconstant integer polynomial
$f(n+P f(n)t)/f(n)$ is congruent to one modulo $P$ and takes
values of absolute value greater than one, a contradiction.
Outside the discriminant and index primes, such a prime gives
a degree-one prime ideal. It therefore splits completely by
normality. Passing to an
infinite subset simultaneously for the finitely many orbits gives
a fixed polynomial
\[
 Q_y(Z)=\prod_{i=1}^e(Z-\xi_i y^{n_i})
       =Z^e+\sum_{i=0}^{e-1}c_i(y)Z^i,\qquad n_i\geq0 ,
\]
whose evaluation at $y_r$ is the minimal polynomial of $T_r$.
Here and below the index $i$ in this product is unrelated to
the cohomological degree.

Write $t_{r,j}$ for the normalized alternating trace of $T_r^j$.
We use two reductions for different purposes. First take the
auxiliary prime $\mathfrak l$ in Lemma~\ref{lem:coeff-special},
in a fixed field containing the coefficients of $Q_y$. At this
prime $y_r$ reduces to $\eta$, $t_{r,0}=1$ and $t_{r,j}$ reduces
to zero whenever $e\nmid j$. Reduce the recurrence
\[
                 t_{r,j+e}+\sum_{i=0}^{e-1}
                                  c_i(y_r)t_{r,j+i}=0 .
\]
For $j=0$ it gives $t_{r,e}\equiv-c_0(\eta)$, a unit.
For $1\leq j<e$ the only possibly nonzero term is
$c_{e-j}(\eta)t_{r,e}$.  The prime can avoid any fixed finite set
as $r$ increases.  It follows that
$Q_\eta(Z)=Z^e-\gamma_H^e$, where $\gamma_H$ may be any one
of the roots at $\eta$, and is a root of unity.  Numbering the
monomials by these distinct roots gives the form in
\eqref{eq:coeff-cyclo}.  At every positive real $y>1$ the
monomials still have pairwise distinct values.  Equality of two
values would force equality first of their exponents by absolute
values, and then of their root-of-unity factors.

We finish the argument at the original field, without assuming
that $T$ has simple spectrum. We now reduce at $\mathfrak r$
above the repetition prime $r$, using the choice for the local
coefficient in \eqref{eq:coeff-char-r}. Complete splitting gives
$y_r=y_0^r\equiv y_0$ there. In particular $\mathfrak r$ and
$\mathfrak l$ are distinct for all sufficiently large primes
in the chosen set, since $y_0-\eta\ne0$. By
\eqref{eq:coeff-trace-r}, for every fixed $j\ge0$ we have
\[
    t_{1,j+e}+\sum_{i=0}^{e-1}c_i(y_0)t_{1,j+i}
            \equiv0\pmod{\mathfrak r}.
\]
The left side is a fixed algebraic number. The congruence for
infinitely many rational primes forces it to vanish.
This gives a recurrence for the traces. To prove a relation for
the operator, consider the matrix
$(t_{r,i+j})_{0\leq i,j<e}$. Its determinant is
\[
 \left(\prod_{\rho}
    \frac{\epsilon_\rho\dim\rho}{P_{\theta_r,q^r}}\right)
        \prod_{i<j}(\xi_i y_r^{n_i}-\xi_j y_r^{n_j})^2 ,
\]
where $\epsilon_\rho$ is the sign of the unique degree of $\rho$.
The first factor is a unit at $r$ by the coprime group orders.
The second is a unit after excluding the finitely many prime
divisors of the nonzero differences at $y_0$. Reducing this
matrix at $\mathfrak r$ yields the corresponding matrix at
index one. Hence $\det(t_{1,i+j})_{0\leq i,j<e}\ne0$.
A recurrence of degree less than $e$ would give a nonzero
linear dependence of its columns. On the other hand the
minimal polynomial of $T$ gives a recurrence and has degree
$\dim K[T]\le e$ by Corollary~\ref{cor:coeff-upper}. Its degree
is therefore $e$. Subtracting two distinct monic recurrences of
degree $e$ would give a shorter one, so the minimal polynomial is
$Q_{y_0}$. The transverse-line argument transports this conclusion
to the stated meridian.
\end{proof}

Meridians in the same $C_\theta$-orbit are conjugate.  Choose one
$\gamma_H$ on each orbit and multiply the meridian operator by
$\gamma_H^{-1}$ over both fields.  The winding-number characters
described in Section~\ref{sec:descent} make these simultaneous
changes a character twist on the braid group.  This does not
change its image algebra.  All traces are multiplied by the same
root of unity at both field sizes, so the two trace congruences
are preserved.  After this choice the relations specialize to
$Z^e=1$ at $y=\eta$.

\section{Descent of the endomorphism algebra}\label{sec:descent}

We use two elementary features of the deformation. First, the
reflection parameters lie on a single monomial curve through a
group-algebra point. Second, reduction at the prime used for
repeating the gallery is compatible with the trace. Together they
allow descent without a formula for the canonical symmetrizing
trace.

Let $D$ be a finite complex reflection group on a complex vector
space $V$. Write $\mathcal A$ for its reflecting hyperplanes and
$e_H$ for the order of the pointwise stabilizer of $H$. We use the hyperplane convention of \cite[\S1]{Losev}.
The distinguished reflection has normal eigenvalue
$\exp(2\pi i/e_H)$. For each orbit take a positive meridian $s_H$ in
$B(D)=\pi_1((V\setminus\bigcup_{H\in\mathcal A}H)/D)$.
For integers $m_{H,j}$ constant on each orbit, a root of unity $\eta$,
and $\omega_H=\exp(2\pi i/e_H)$, consider the algebra
\begin{equation}\label{eq:descent-H}
 \mathcal H_y=
 \overline{\mathbb Q}[B(D)]\Big/
 \left\langle
 \prod_{j=0}^{e_H-1}
    \bigl(s_H-\omega_H^{-j}(y/\eta)^{m_{H,j}}\bigr)
       \ \middle|\ H\in\mathcal A
 \right\rangle
\end{equation}
at $y\in\overline{\mathbb Q}^{\,\times}$. A common scalar on all
parameters of one orbit can be absorbed by rescaling the corresponding
meridians. Indeed the invariant polynomial
$\prod_{H\in\mathcal O}\alpha_H^{e_H}$, with $\alpha_H$ a linear
equation of $H$, has winding number one along a positive meridian
for $\mathcal O$ and zero on the other meridians. To see invariance,
its transforms are constant multiples of it. For a generating
reflection evaluate the quotient at a generic point on its
hyperplane, cancelling the vanishing factor first if necessary.
The quotient is one. This gives the required characters of $B(D)$.
At $y=\eta$ the presentation gives $s_H^{e_H}=1$ for each
meridian. The monodromy epimorphism $B(D)\to D$ therefore
induces a surjection onto $\overline{\mathbb Q}[D]$. It is
an isomorphism by equality of dimensions. We use the Brou\'e--Malle--Rouquier freeness theorem with
parameters indexed by hyperplane orbits as in \cite[\S1]{Losev}.
For this convention see the case references following
Theorem~3.2 in \cite[\S3.1]{CC}, taking tensor products for
direct factors, and the characteristic-zero argument of
\cite[Theorem~1.3]{Etingof}.

\begin{lemma}\label{lem:descent-ss}
For every real algebraic $y>1$, the algebra \eqref{eq:descent-H}
is split semisimple of dimension $|D|$.
\end{lemma}
\begin{proof}
The dimension follows from the freeness theorem just recalled. It suffices to prove semisimplicity over
$\mathbb C$. Subtract $m_{H,0}$ from all the exponents in an orbit by
the rescaling just described. Set
\[
 z=\frac{\log y-\log\eta}{2\pi i},\qquad
 k_{H,j}=(m_{H,[-j]}-m_{H,0})z ,
\]
where $[-j]$ denotes the least nonnegative residue modulo $e_H$,
$\log y$ is real and $\log\eta$ is any imaginary logarithm.
We use \cite[\S5.2.5]{GGOR} with the correction in
\cite[\S9]{GGORcorr}, which puts $\det(s)^j$ in the relation
for a distinguished reflection $s$. Indeed replacing $j$ by
$[-j]$ in \eqref{eq:descent-H} after rescaling gives exactly
$\omega_H^j\exp(2\pi i k_{H,j})$. The Euler scalars
in \cite[\S3]{GGOR} are rational linear combinations of the
$k_{H,j}$. To see this, take the trace on a simple $D$-module
$E$ of the sum over $H$ of the elements
$\sum_j e_H k_{H,j}\varepsilon_{H,j}$, where $\varepsilon_{H,j}$ are
the character idempotents of the cyclic pointwise stabilizer, and
divide by $\dim E$. Each idempotent has integral trace, so every
difference of Euler scalars is in $\mathbb Q z$. As
$\operatorname{Im}z\ne0$, no such difference is a nonzero
integer. By
\cite[Corollary~2.20 and Theorem~5.14]{GGOR}, category $\mathcal O$
is semisimple and its Serre quotient by the torsion objects is the
category of finite-dimensional modules over the Hecke algebra.
The same freeness theorem supplies the dimension hypothesis there.
This proves the assertion.
\end{proof}

\begin{lemma}[Descent by reduction of the trace]\label{lem:descent-trace}
Fix a positive real algebraic number $y_0>1$. Let $\mathcal R$ be
an infinite set of rational primes splitting completely in a number
field containing $y_0$, $\eta$ and all $\omega_H$. Put
$y_r=y_0^r$ for $r\in\mathcal R$ and $y_1=y_0$. Suppose that for
$r\in\mathcal R\cup\{1\}$ one has a representation
\[
  f_r:K[B(D)]\longrightarrow A_r,\qquad
  A_r=\prod_{\lambda\in\Lambda_r}
          \operatorname{End}_{K}(V_{\lambda,r}),
  \qquad \dim A_r\le |D|,
\]
over an algebraically closed field $K$ containing $\overline{\mathbb Q}$, with trace $t_r=\sum_{\lambda}b_{\lambda,r}
\operatorname{Tr}_{V_{\lambda,r}}\circ f_r$. Assume that all values $t_r(u)$ for $u\in B(D)$
and all coefficients $b_{\lambda,r}$ are algebraic, and that $\dim A_r=|D|$ for $r\in\mathcal R$. We extend scalars to $K$ on the Hecke algebras. Assume the following.
\begin{enumerate}
\item For every index $r$, $f_r$ factors through $\mathcal H_{y_r}$.
For $r\in\mathcal R$ the map $f_r$ is onto.
\item For $r\in\mathcal R$ the coefficients $b_{\lambda,r}$ are
units at a chosen prime over $r$ in $\overline{\mathbb Q}$, with
finitely many exceptions.
\item For each braid $u$ the traces $t_r(u)$ and $t_1(u)$ are
integral and congruent at that prime for all but finitely many
$r\in\mathcal R$.
\end{enumerate}
Then $f_1$ induces an isomorphism $\mathcal H_{y_0}\simeq A_1$.
\end{lemma}

\begin{proof}
Write $n=|D|$. Choose $n$ braids $u_i$ whose images form a basis
at $y_0$. Choose a number field containing $\eta$, $y_0$ and
all $\omega_H$, and use its Laurent polynomial ring in $y$.
Base change of the free generic algebra along
$u_{H,j}\mapsto\omega_H^{-j}(y/\eta)^{m_{H,j}}$ gives a free
module of rank $n$. Its presentation specializes to
\eqref{eq:descent-H}, since scalar extension commutes with this
quotient. In a basis of the free module the coordinate determinant
of the $u_i$ is nonzero at $y_0$.
The determinant of the regular trace pairing
\[
  \det\bigl(\operatorname{Tr}(L_{u_iu_j})\bigr)_{i,j=1}^{n}
\]
is also nonzero there by Lemma~\ref{lem:descent-ss}. Here $L$ denotes
left multiplication. Both determinants are Laurent polynomials
with algebraic coefficients. Outside a fixed finite set of primes
their coefficients are integral and their nonzero values at
$y_0$ are units. Splitting implies $y_r=y_0^r\equiv y_0$ at
the chosen prime over $r$, as $y_0$ has residue in $\mathbb F_r$.
Thus both determinants at $y_r$ are units as well. No splitting
condition on the fields of the trace coefficients is required.

For these $r$, the surjection at $y_r$ is an isomorphism by the
dimension equality. On the block $\lambda$ the regular trace is
$\dim V_{\lambda,r}$ times the matrix trace. Replacing the regular
trace by $t_r$ therefore multiplies the determinant by
\[
  \prod_{\lambda\in\Lambda_r}
   \left(\frac{b_{\lambda,r}}{\dim V_{\lambda,r}}\right)^{
                          (\dim V_{\lambda,r})^2}.
\]
This is a unit for sufficiently large $r$, since
$(\dim V_{\lambda,r})^2\le n$ and each numerator is a unit.
The congruences for the finite list of products $u_iu_j$ imply that
$\det(t_1(u_iu_j))\ne0$. Every element of the kernel of the induced
map at $y_0$ belongs to the radical of this pairing. The kernel is
zero, and the dimensions give surjectivity.
\end{proof}

\begin{remark}
In the application $b_{\lambda,r}$ is a signed unipotent degree
divided by a nonzero Euler characteristic. If numerator and
denominator range over evaluations at $y_0^r$ of finite lists of
polynomials with algebraic coefficients whose values at $y_0$ are
nonzero, the unit hypothesis follows by excluding the finitely
many primes dividing those values or the denominators of the
coefficients. The labels need not be matched between different
values of $r$.
\end{remark}

\subsection{The double centralizer}

The surjectivity in \cite[Theorem~5.5]{ZDisjoint} concerns
the abstract braid centralizer on ordinary flags for minimum
elements in the specified separated classical elliptic classes.
For the present periodic ribbons we determine the algebra
generated by angular transport on a multiplicity space.

\begin{theorem}\label{thm:coeff-DC}
For each irreducible unipotent coefficient $\theta$ on a
non-extendable periodic ribbon, the meridian operators after
the character twist above induce a split semisimple algebra
isomorphism
\[
 K\otimes_{\overline{\mathbb Q}}\mathcal H_{q^{1/a}}(C_\theta)
          \simeq \operatorname{End}_{K\Gamma}(\mathcal V_\theta).
\]
The endomorphisms commuting with this algebra are precisely the
image of $K\Gamma$.
\end{theorem}
\begin{proof}
Fix an embedding of the algebraic numbers in $K$. Take
$D=C_\theta$ in Lemma~\ref{lem:descent-trace}. The algebra $A_r$
is the commutant of $\Gamma_r$ on $\mathcal V_{\theta_r}$, with
$\Gamma_1=\Gamma$ and $\theta_1=\theta$. Its blocks are the
endomorphism algebras of the multiplicity spaces. The dimension
bound is Corollary~\ref{cor:coeff-upper}. For large admissible
$r$ the bound is attained and the action is onto by
Corollary~\ref{cor:coeff-large}. Proposition~\ref{prop:coeff-rank-one}
gives simultaneous relations on an infinite subset, with the
same normalization at index one and at each $r$ in this subset.
The winding-number rescaling multiplies the trace at a fixed
braid by the same root of unity at both indices.

For the functional $t_r$ take the normalized alternating trace.
The congruences follow from Proposition~\ref{prop:coeff-lifts}.
By disjointness the coefficient of each matrix trace is
$\pm\dim\rho/P_{\theta_r,q^r}$. For large $r$ these numbers are units at $r$ by
\eqref{eq:degree-ind}. Indeed irreducible degrees divide the
respective group orders, and $|\Gamma_r|\equiv|\Gamma|$ and
$|M_r|\equiv |M|$ modulo $r$.
Lemma~\ref{lem:descent-trace} gives the first isomorphism.
For the second assertion decompose
$\mathcal V_\theta=\bigoplus_\rho V_\rho\otimes E_\rho$ into the
nonzero isotypic spaces. The commutant of
$\prod_\rho\operatorname{End}(E_\rho)$ acts by the full matrix
algebras on the factors $V_\rho$, independently for each $\rho$.
This is exactly the image of $K\Gamma$ by semisimplicity.
\end{proof}

To compare conventions, the entire $\theta$-isotypic component
is $V_\theta\otimes\mathcal V_\theta$. Its $\Gamma$-endomorphism
algebra has an extra factor $\operatorname{End}_K(V_\theta)$.
Theorem~\ref{thm:coeff-DC} uses the second tensor factor and
parameters obtained from the meridian spectra. Identifying
these parameters with the prescribed specialization of
\cite[(3.2) and Conjecture~3.3]{TX} would require a comparison
of the two parameter systems and of the coefficient conventions.
The theorem concerns the image of the geometric braid action.
It neither identifies an abstract braid centralizer nor specifies
a canonical symmetrizing trace.

\begin{corollary}[Weights and the scalar action of a split power]\label{cor:weight-after-descent}
For a non-extendable ribbon the $\rho$-multiplicity space of
$\mathcal V_\theta$, if nonzero, is pure of weight
\[
                   \frac{2k}{d}(c_\rho-c_\theta),
  \qquad c_\xi=2N_\xi-a_\xi-A_\xi ,
\]
where $N_\xi$ is the number of positive roots of the group
to which $\xi$ belongs. For sufficiently divisible $n$ the
action of $(F^n)^*$ on this space is the scalar
$q^{nk(c_\rho-c_\theta)/d}$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:coeff-DC} the dimension bound of
Corollary~\ref{cor:coeff-upper} is attained. Choose $n$ as in
Lemma~\ref{lem:coeff-frobenius}, enlarging it so that the split
power fixes the finite group actions and defines all the maps
and lifts in finitely many braid words whose operators span
$\operatorname{End}_{K\Gamma}(\mathcal V_\theta)$. It commutes
with these operators, including the inverse moves and the
intertwiners on the coefficient. It also commutes with $\Gamma$.
Thus it is central in this endomorphism algebra and acts by
a scalar in each block. Lemma~\ref{lem:coeff-frobenius}
determines the scalar, which gives the stated weight.
\end{proof}

\begin{corollary}[The entire unipotent part of the cover]\label{cor:entire}
Let $\mathcal U\subset H_c^*(Y,K)$ be the sum of the unipotent
$M$-isotypic components for a non-extendable ribbon. Its
different cohomological degrees are pairwise disjoint as
$\Gamma$-modules. The actions of $M$ and $B(C)$ together
generate $\operatorname{End}_{K\Gamma}(\mathcal U)$. For each
orbit $\mathcal O$ of $C$ on the unipotent characters of $M$
choose $\theta\in\mathcal O$ and set
$U_{\mathcal O}=\bigoplus_{\mu\in\mathcal O}V_\mu$. There is a
noncanonical algebra isomorphism
\[
 \operatorname{End}_{K\Gamma}(\mathcal U)
   \simeq\prod_{\mathcal O}
       \operatorname{End}_K(U_{\mathcal O})
       \otimes_K
       \bigl(K\otimes_{\overline{\mathbb Q}}
                      \mathcal H_{q^{1/a}}(C_\theta)\bigr),
\]
where the parameter choices may depend on the orbit.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:coeff-DC} gives equality in
Corollary~\ref{cor:coeff-upper} for every unipotent
coefficient. Distinct orbits therefore have disjoint
$\Gamma$-supports. Within an orbit, transport identifies
all the multiplicity spaces degree by degree. This proves
disjointness and the displayed decomposition.

The image of $KM$ contains the isotypic projectors and the
full matrix algebra on each $V_\mu$. In the corner for
$\theta$ a braid with image $v\in C_\theta$ acts as
$\widehat\theta(1,v)\otimes A_u$. Multiplying by the inverse
of the first factor isolates $A_u$. The character rescaling
does not affect the generated algebra, so this corner is full
by Theorem~\ref{thm:coeff-DC}. For every other label in the
orbit an invertible braid operator transports the corner to
that label. Composing this operator with the projectors
on the two sides provides all the intervening matrix blocks.
\end{proof}

\begin{example}
Take $G=\mathrm{GL}_5$ split and the permutation $c=(1\,5\,2)$
in the convention $c(1)=5$, $c(5)=2$, $c(2)=1$. Its one-line
form is $[5,1,3,4,2]$. Take $I=\{s_3\}$, so $c$ fixes the two
coordinates $3,4$. A vector with entries on $1,5,2$ equal to
$1,\zeta^{-1},\zeta^{-2}$ and zeros elsewhere spans a maximal
$\zeta$-eigenspace for $\zeta=\exp(2\pi i/3)$. Choose the phase
so that the real part is positive on $1,2$, in that order,
and negative on $5$. For instance multiply by $\exp(-\pi i/4)$.
These inequalities put its real part in the indicated face,
so the angle $2\pi/3$ gives $\underline c$. The relative group
has order three. The Levi has a split $\mathrm{GL}_2$ on the
last two zero coordinates and a torus on the triple. The
trivial and Steinberg coefficients of the $\mathrm{GL}_2$
factor are both fixed. Each gives three distinct constituents
of multiplicity one, since its commutant is generated by one
operator and has dimension three. Their sets of constituents
are disjoint by Corollary~\ref{cor:coeff-upper}.

We give the degrees and weights explicitly. Write each simple
generator by its index. The word $234321$ for $\underline c$ is
obtained by moving the first letter of $123432$ to the end.
This is the variety $X_{4,3}$ of \cite[\S1]{DudasA} up to the
cyclic identification. Here $s_1$ commutes with $s_3$, so both
coefficient labels are unchanged. Recall the elementary
$d$-induction formula for $X_{n,d}$ in split $\mathrm{GL}_{n+1}$,
as stated in \cite[Conjecture~1.4]{DudasA} and proved by
\cite[Theorem~3.1 and Corollary~3.2]{DudasA} together with
\cite[Theorem~4.2 and Remark~4.4]{BDR}.
Given a partition $\mu$ of $n+1-d$, use the $\beta$-set
$X_\mu=\{\mu_i+r-i:1\le i\le r\}$, padding by zero parts so
that $0,\ldots,d-1$ belong to it. For each $x\in X_\mu$ with
$x+d\notin X_\mu$, replace $x$ by $x+d$ and read off the new
partition $\rho$. This constituent occurs once, in degree
\begin{equation}\label{eq:elementary-hook}
  2\bigl(n+x-\#\{y\in X_\mu:y<x\}\bigr)
       -\#\{y\in X_\mu:x<y<x+d\}.
\end{equation}
Its weight is $2(n+1+x-r)$, also obtained here from
Corollary~\ref{cor:weight-after-descent}. With the coefficient
on the torus understood, the calculation is
\[
\begin{array}{ccrccc}
\toprule
\mu & X_\mu & x &\rho &\text{degree}&\text{weight}\\ \midrule
(2)&\{0,1,2,5\}&0&(2,1^3)&6&2\\
   &&1&(2,2,1)&7&4\\
   &&5&(5)&12&12\\ \midrule
(1,1)&\{0,1,2,4,5\}&0&(1^5)&6&0\\
     &&4&(3,2)&9&8\\
     &&5&(4,1)&10&10\\ \bottomrule
\end{array}
\]
In particular the two degree-six constituents have different
weights.
\end{example}

\begin{example}[Six constituents for a cuspidal coefficient]\label{ex:so11}
Let $G=\mathrm{SO}_{11}$ be split over a field of odd order.
Use the roots $e_i$ and $e_i\pm e_j$ for $i<j$ as positive
roots in type $B_5$. Take the parabolic $I$ of type $B_2$ on
coordinates $4,5$. Let $b$ fix these coordinates and send
$e_1\mapsto e_2\mapsto e_3\mapsto-e_1$. Its inversions are
\[
 e_3,\quad e_1+e_3,\quad e_2+e_3,\quad
 e_3\pm e_4,\quad e_3\pm e_5 .
\]
Thus $\ell(b)=7$ and $b^3=w_0w_I$ has length $25-4=21$.
The lift $\mathbf b=\underline b$ commutes with the simple lifts
in $I$ and $\mathbf b^3\underline{w_I}=\underline{w_0}$ by
length additivity. In particular $\mathbf b^6=\Pi_I$.

For $\zeta=\exp(2\pi i/6)$ the eigenspace is spanned by
$(1,\zeta^{-1},\zeta^{-2},0,0)$. The signed permutations on
the last two coordinates have orders dividing four, so no
element of $W_I b$ contributes another $\zeta$-eigenvector.
The ribbon is non-extendable. On the first three coordinates
a signed permutation preserving the line acts by a sixth root
of unity and each such scalar occurs as a power of $b$.
The pointwise stabilizer is $W_I$. Hence $C$ is cyclic of order
six. On the Levi take the trivial character on the torus and
the cuspidal unipotent character on the split factor of type
$B_2$ \cite[\S4.3]{DMR}. The coefficient is fixed since the
action preserves the pinning and is trivial on the $B_2$
diagram. Its commutant is semisimple of dimension six by
Theorem~\ref{thm:coeff-DC}. It is commutative because the
braid group of a line with one reflecting point is cyclic.
The multiplicity space therefore contains exactly six different
simple $\Gamma$-modules, each once. By
Corollary~\ref{cor:entire} none occurs for the trivial
coefficient.
Reversing the coordinate numbering gives
$v_{3,2}=s_4s_3s_2s_1s_0s_1s_2$ in the convention of
\cite[\S2.6]{ZDegrees}, with $s_0$ the first sign change.
The cuspidal symbol $(\{0,1,2\},\varnothing)$ becomes
$(A,B)=(\{0,\ldots,5\},\{0,1,2\})$ after three shifts.
The coefficient is self-dual. By \cite[Theorem~4.1 and
\S4.4]{ZDegrees} the only moves take $x\in A$ to $x+3$ in
$B$, since every reverse destination is occupied. Reading
the longer row first as a beta-set gives the principal-series
bipartitions and their compact degrees and weights
\[
 \rho_x=(1^{5-x},(x)),\qquad
 (i_x,j_x)=(7+x,2+2x),\qquad 0\le x\le5,
\]
with zero parts omitted. Indeed $j_x=2(2+x+3-4)$ and
$i_x-j_x=5-x$ by \cite[(4.1)]{ZDegrees}.

In this example we can also compute the meridian. Extend
$\theta$ by letting $C$ act trivially on $V_\theta$, as
permitted by the pinning calculation in
Proposition~\ref{prop:coeff-stabilizer}. The positive meridian
rotates by $2\pi/6$, one whole gallery period. Its operator
$T$ on $\mathcal V_\theta$ is therefore $F^*$ by
Lemma~\ref{lem:angular}. Here is an explicit marking.
Let $a$ interchange the original $e_1,e_2$, and take
$x=e^{\pi i/4}(1,\zeta^{-1},\zeta^{-2},0,0)$. The real
coordinates satisfy $\Re x_2>\Re x_1>\Re x_3>0$. Hence
the chamber is obtained by applying $a$ to the standard
one. Since $\ell(ab)=6$ and $\ell(aba)=7$, cycling the
initial $a$ gives the angular lift $\underline{aba}$.
The cyclic map commutes with $F$ on the split cover.
Moving one full period is $F$ by
\cite[Definition~7.21(ii)]{DM}. Moreover $F_I(m)=m$ gives
$F(m)=\dot b^{-1}m\dot b$, whence
\[
    F^* S_m(F^*)^{-1}=S_{\dot b m\dot b^{-1}} .
\]
The lift $\dot b$ centralizes the derived Levi by the pinning
calculation, and the coefficient is trivial on the torus.
Thus $T(f)=F^*\circ f$ on the multiplicity space and $F^*$
on the isotypic part is $1\otimes T$.

Insert $c_2=s_1s_0$ in the reversed numbering before
$\mathbf b$. The contracted product of
\cite[Proposition~7.19(i)--(ii)]{DM} is $F$-equivariant
since the lifts are $F$-fixed. On the inner flags $F_I=F$,
and the torus acts trivially on their cohomology.
By \cite[Lemma~4.5 and its proof]{ZDegrees} the inner cuspidal line has
eigenvalue $-q$, whereas the principal series on the resulting
ordinary gallery has Frobenius phase $+1$. Thus if $T$ has
eigenvalue $\lambda_x$ on $\rho_x$, the product
$-q\lambda_x$ is positive of absolute value $q^{x+2}$.
Consequently $\lambda_x=-q^{x+1}$ and
\[
 \operatorname{End}_{K\Gamma}(\mathcal V_\theta)
   \simeq K[Z]\bigg/\left(\prod_{a=1}^6(Z+q^a)\right),
 \qquad Z\longmapsto T .
\]
The six eigenvalues are distinct and at $q=\zeta$ they
specialize to all sixth roots of unity.

The following table lists the actual exponents. The index
$x$ stands for $\rho_x$, and the last row records $T$.
\[
\begin{array}{c|rrrrrr}
 x&0&1&2&3&4&5\\ \hline
 i_x&7&8&9&10&11&12\\
 j_x&2&4&6&8&10&12\\
 T&-q&-q^2&-q^3&-q^4&-q^5&-q^6
\end{array}
\]

The normalized alternating trace extracts the constant
coefficient in the basis $1,T,\ldots,T^5$. Indeed, for
$1\le r\le5$ a fixed point of $F^r$ followed by any right
translation on $Y$ would project to a parabolic $P$ with
$P=F^rP$. For $1\le a\le3$ the position from $P$ to
$F^aP$ is $b^a$ by length additivity, excluding $r\le3$.
For $r=4,5$ the positions from $P$ to $F^3P$ and back
would have lengths $21$ and $7(r-3)$, which is impossible.
The map with pullback $S_m(F^r)^*$ is
$F^r\circ R_m=R_{F^r(m)}\circ F^r$, with $R_m$ right
translation. Frobenius permutes the finite group of right
translations. Thus some power has trivial translation part,
giving a finite Galois descent datum, effective since $Y$
is quasi-projective. Applying the Grothendieck--Lefschetz
trace formula on the descended variety and then
\eqref{eq:coeff-projection} gives
\[
         t_{\theta,q}(T^r)=
         \begin{cases}1&r=0,\\0&1\le r\le5.\end{cases}
\]
Here $t_{\theta,q}$ denotes its linear extension to the
geometric image.
\end{example}

\section{Constant coefficients and extensions}\label{sec:extensions}

We use the geometric transitivity of Digne and Michel to
record the consequence for constants. This argument also
locates the coefficients that one can recover from a given
extension. Denote the positive braid monoid on $I$ by $B_I^+$.

\begin{corollary}\label{cor:extension}
For any extension $(J,\mathbf v)$ of $(I,\mathbf b\phi)$ the
graded decomposition in Theorem~\ref{thm:main}\textup{(iii)}
holds. With $Z$ as there,
\[
 H_c^s(Z,K)^M=
 \begin{cases}
    K(-\ell(\mathbf v))&s=2\ell(\mathbf v),\\
    0&\text{otherwise}
 \end{cases}
\]
for a sufficiently divisible split Frobenius power. In
particular the cohomology of $X_G(I,\mathbf b\phi)$ with
constant coefficients has disjoint constituents in different
degrees for every periodic ribbon.
\end{corollary}
\begin{proof}
For an arbitrary extension, let $\psi$ be the action of
$\mathbf b\phi$ on $I$. Expanding the power of
$\mathbf v\mathbf b\phi$ and cancelling that of $\mathbf b\phi$
gives
\[
  (\mathbf v\psi)^d=(\underline{w_I}^{\,2}
  \underline{w_J}^{\,-2})^k\psi^d,\qquad \psi^d J=\phi^d J=J.
\]
Here the Weyl component of $(\mathbf b\phi)^d$ is trivial.
Thus $\mathbf v\psi$ is a ribbon in $W_I$ by
\cite[Theorem~8.3(i)]{DM}. By \cite[Proposition~7.19(ii)]{DM},
\[
 X_G(J,\mathbf v\mathbf b\phi)
     \simeq Y\times_M Z,\qquad Z=X_{L_I}(J,\mathbf v\psi).
\]
Finite descent and K\"unneth give
$H_c^*(Y)\otimes_{KM}H_c^*(Z)$. Splitting the second factor
into isotypic components proves the decomposition with
$\mathcal V_{\mu^\vee}$ on the first factor.

For the assertion on $M$-invariants insert an unrestricted
$J$-step on complete flags of $L_I$ before $\mathbf v$.
By \cite[Corollary~7.20 and proof of
Corollary~7.33(iii)]{DM} its cohomology is that of
$Z$ tensored with the cohomology of the flag variety of
$L_J$. The latter has trivial group action and Poincar\'e
polynomial $\sum_{x\in W_J}z^{2\ell(x)}$. Its degree-$2i$
term consists of copies of $K(-i)$ by the Schubert paving,
with the twist convention of Section~\ref{sec:prelim}.
On the other hand
stratify that step by $x\in W_J$. The ordinary gallery for
$\underline x\mathbf v$ has a single trivial constituent in
degree $2\ell(x)+2\ell(\mathbf v)$ with the corresponding
Tate twist by \cite[3.3.14]{DMR}. Taking $M$-invariants is exact.
Parity splits the localization sequences into short exact
sequences. Dividing the resulting polynomial by the flag
polynomial gives the claimed line, with its twist.

Finally choose $J$ minimal among extensions, including the
identity extension. A further proper extension would give
a smaller $J$ by multiplication inside $B_I^+$.
Corollary~\ref{cor:coeff-upper} applies at this minimal $J$.
The trivial coefficient at $I$ occurs as a graded direct
summand there, shifted in degree by $2\ell(\mathbf v)$.
This proves the assertion.
\end{proof}

\begin{example}
In the $\mathrm{GL}_2$ example of Section~\ref{sec:prelim}
with $I=S$ and $(d,k)=(2,1)$ the outer quotient is a point.
The inner gallery for $J=\varnothing$ contributes the trivial
line in degree two and the Steinberg representation in degree
one. Only the first summand is used to descend disjointness
to the point. In general the decomposition need not detect
every unipotent coefficient at $I$.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:coeff-stabilizer},
Corollary~\ref{cor:coeff-upper} and
Theorem~\ref{thm:coeff-DC} give \textup{(i)}.
Corollaries~\ref{cor:weight-after-descent} and
\ref{cor:entire} give \textup{(ii)} and
Corollary~\ref{cor:extension} gives \textup{(iii)}.
\end{proof}


\begin{thebibliography}{99}\small\raggedright\setlength{\itemsep}{4pt plus 1pt minus 1pt}

\bibitem{BBDperverse} A.~Beilinson, J.~Bernstein and P.~Deligne,
Faisceaux pervers, \emph{Ast\'erisque} \textbf{100} (1982), 5--171.

\bibitem{BDR} C.~Bonnaf\'e, O.~Dudas and R.~Rouquier,
Translation by the full twist and Deligne--Lusztig varieties,
\emph{J. Algebra} \textbf{558} (2020), 129--145, \href{https://arxiv.org/abs/1810.09403}{arXiv:1810.09403}.

\bibitem{BroueBoston} M.~Brou\'e,
\href{https://webusers.imj-prg.fr/~michel.broue/boston.pdf}{Reflection groups, braid groups, Hecke algebras, finite reductive groups},
\emph{Current Developments in Mathematics} \textbf{2000}, 1--107.

\bibitem{BroueMalle} M.~Brou\'e and G.~Malle,
\href{https://www.numdam.org/item/AST_1993__212__119_0/}{Zyklotomische Heckealgebren},
\emph{Ast\'erisque} \textbf{212} (1993), 119--189.

\bibitem{BMM} M.~Brou\'e, G.~Malle and J.~Michel,
\href{https://www.numdam.org/item/AST_1993__212__7_0/}{Generic blocks of finite reductive groups},
\emph{Ast\'erisque} \textbf{212} (1993), 7--92.

\bibitem{BM97} M.~Brou\'e and J.~Michel, \href{https://doi.org/10.1007/978-1-4612-4124-9_4}{Sur certains \'el\'ements r\'eguliers des groupes de Weyl et les vari\'et\'es de Deligne--Lusztig associ\'ees}, in \emph{Finite reductive groups, related structures and representations}, Progress in Mathematics \textbf{141}, Birkh\"auser, 1997, 73--139.

\bibitem{CC} E.~Chavli and M.~Chlouveraki,
The freeness and trace conjectures for parabolic Hecke subalgebras,
\href{https://arxiv.org/abs/2007.11535v2}{arXiv:2007.11535v2}.

\bibitem{CravenI} D.~A.~Craven, On the cohomology of Deligne--Lusztig varieties,
\href{https://arxiv.org/abs/1107.1871}{arXiv:1107.1871}.

\bibitem{CravenII} D.~A.~Craven, Perverse equivalences and Brou\'e's conjecture II: the cyclic case,
\href{https://arxiv.org/abs/1207.0116}{arXiv:1207.0116}.

\bibitem{WeilII} P.~Deligne,
\href{https://doi.org/10.1007/BF02684780}{La conjecture de Weil, II},
\emph{Publ. Math. IH\'ES} \textbf{52} (1980), 137--252.

\bibitem{DL} P.~Deligne and G.~Lusztig,
Representations of reductive groups over finite fields,
\emph{Ann. of Math.} (2) \textbf{103} (1976), 103--161.

\bibitem{DMR} F.~Digne, J.~Michel and R.~Rouquier,
\href{https://doi.org/10.1016/j.aim.2006.06.001}{Cohomologie des vari\'et\'es de Deligne--Lusztig},
\emph{Adv. Math.} \textbf{209} (2007), 749--822, \href{https://arxiv.org/abs/math/0410454}{arXiv:math/0410454}.

\bibitem{DM2006} F.~Digne and J.~Michel,
\href{https://doi.org/10.1017/S0027763000009260}{Endomorphisms of Deligne--Lusztig varieties},
\emph{Nagoya Math. J.} \textbf{183} (2006), 35--103.

\bibitem{DM} F.~Digne and J.~Michel, Parabolic Deligne--Lusztig varieties,
\emph{Adv. Math.} \textbf{257} (2014), 136--218, \href{https://arxiv.org/abs/1110.4863}{arXiv:1110.4863}.

\bibitem{DMbook} F.~Digne and J.~Michel,
\emph{Representations of Finite Groups of Lie Type}, 2nd ed.,
London Mathematical Society Student Texts \textbf{95},
Cambridge University Press, 2020.

\bibitem{DudasA} O.~Dudas,
Cohomology of Deligne--Lusztig varieties for unipotent blocks
of $\mathrm{GL}_n(q)$, \emph{Represent. Theory} \textbf{17}
(2013), 647--662. Numbering as in
\href{https://arxiv.org/abs/1112.5383}{arXiv:1112.5383}.

\bibitem{Ete} A.~Eteve,
On the Brou\'e--Digne--Michel conjectures: disjointness of the
cohomology groups, \href{https://arxiv.org/abs/2611.16017v3}{arXiv:2611.16017v3}.

\bibitem{EteveGeneric} A.~Eteve, Generic unipotent representations of finite reductive groups,
\href{https://arxiv.org/abs/2611.16014v2}{arXiv:2611.16014v2}.

\bibitem{Etingof} P.~Etingof, Proof of the Brou\'e--Malle--Rouquier
conjecture in characteristic zero (after I.~Losev and
I.~Marin--G.~Pfeiffer), \href{https://arxiv.org/abs/1606.08456}{arXiv:1606.08456}.

\bibitem{GeckMalle} M.~Geck and G.~Malle,
\emph{The Character Theory of Finite Groups of Lie Type: A Guided Tour},
Cambridge University Press, 2020.

\bibitem{GGOR} V.~Ginzburg, N.~Guay, E.~Opdam and R.~Rouquier,
On the category $\mathcal O$ for rational Cherednik algebras,
\emph{Invent. Math.} \textbf{154} (2003), 617--651.
Numbering as in \href{https://arxiv.org/abs/math/0212036}{arXiv:math/0212036}.

\bibitem{LS} G.~I.~Lehrer and T.~A.~Springer,
\href{https://www.cambridge.org/core/journals/canadian-journal-of-mathematics/article/reflection-subquotients-of-unitary-reflection-groups/22B10EB476DB2D2699E358E5CA06E4D7}{Reflection subquotients of unitary reflection groups},
\emph{Canad. J. Math.} \textbf{51} (1999), 1175--1193.

\bibitem{Losev} I.~Losev,
Finite dimensional quotients of Hecke algebras,
\href{https://arxiv.org/abs/1407.6375}{arXiv:1407.6375}.

\bibitem{MalleExt} G.~Malle,
\href{https://doi.org/10.1016/j.jalgebra.2008.06.033}{Extensions of unipotent characters and the inductive McKay condition},
\emph{J. Algebra} \textbf{320} (2008), 2963--2980.

\bibitem{MathasHecke} A.~Mathas,
\emph{Iwahori--Hecke algebras and Schur algebras of the symmetric group},
University Lecture Series \textbf{15}, AMS, 1999.

\bibitem{Rickard} J.~Rickard,
\href{https://www.numdam.org/item/PMIHES_1994__80__81_0/}{Finite group actions and \'etale cohomology},
\emph{Publ. Math. IH\'ES} \textbf{80} (1994), 81--94.

\bibitem{GGORcorr} R.~Rouquier, \emph{Errata}, \S9, Category
$\mathcal O$ for rational Cherednik algebras,
\url{https://www.math.ucla.edu/~rouquier/papers/corr.pdf}.

\bibitem{SpringerReg} T.~A.~Springer,
\href{https://mathweb.ucsd.edu/~nwallach/Springer-reg.pdf}{Regular elements of finite reflection groups},
\emph{Invent. Math.} \textbf{25} (1974), 159--198.

\bibitem{TX} M.-T.~Q.~Trinh and T.~Xue,
Level-rank dualities from $\Phi$-cuspidal pairs and affine Springer fibers,
\href{https://arxiv.org/abs/2311.17106}{arXiv:2311.17106}.

\bibitem{Varshavsky} Y.~Varshavsky, Lefschetz--Verdier trace
formula and a generalization of a theorem of Fujiwara,
\emph{Geom. Funct. Anal.} \textbf{17} (2007), 271--319,
\href{https://arxiv.org/abs/math/0505564v2}{arXiv:math/0505564v2}.

\bibitem{BZ} B.~Zhang, The Kessar--Linckelmann refinement of
Brou\'e's abelian defect group conjecture and the Brou\'e--Digne--Michel
conjectures, \href{https://hexagonmath.org/2612.03665v1}{Hexagon 2612.03665v1}
(2026), also deposited at \href{https://doi.org/10.5281/zenodo.25401537}{Zenodo 25401537}.

\bibitem{ZConcentration} Y.~Zhang, \emph{Cohomological Concentration and Mackey Filtrations for Deligne--Lusztig Induction}, \href{https://hexagonmath.org/2612.06122v1}{Hexagon 2612.06122v1} (2026).

\bibitem{ZDegrees} Y.~Zhang, \emph{Explicit Cohomological Degrees of Relative Deligne--Lusztig Varieties in Classical Types}, \href{https://hexagonmath.org/2612.06123v1}{Hexagon 2612.06123v1} (2026).

\bibitem{ZDisjoint} Y.~Zhang, \emph{Disjoint cohomology of elliptic
Deligne--Lusztig varieties in classical types}, \href{https://hexagonmath.org/2612.06117v1}{Hexagon 2612.06117v1} (2026).

\bibitem{ZRepeated} Y.~Zhang, \emph{Repeated Cycles, Parity Overlap and Generic Degrees in Deligne--Lusztig Cohomology}, \href{https://hexagonmath.org/2612.06124v1}{Hexagon 2612.06124v1} (2026).

\end{thebibliography}
\end{document}